\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cm.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cmextra.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/symbols.map}
\documentclass[a4paper,11pt]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{proposition}{Proposition}

\newcommand{\C}{\mathbb C}

\title{Projection Geometry and Normal Representation in von Neumann and Jordan Operator Algebras: A Structural and Equational Survey}
\author{Joaquim Reizi Higuchi\\\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID: 0009-0006-1392-3770}}
\date{25 December 2026 (expanded survey version 0.6.2)}
\begin{document}
\maketitle
\begin{abstract}
We survey von Neumann algebras, JBW algebras and their projection-event semantics, separating Jordan and associative reconstruction, factorial type, normality, state extension, finite tracial approximations, and exact representation. One hundred primary articles provide the mathematical source base, organised by signatures, model classes, normal morphisms, structural decompositions, logical theories, and compositional quantum-information semantics. Particular attention is given to the passage from approximate finite matrix relations to exact ultraproduct witnesses, the distinction between normal state extension and modularly invariant conditional expectations, and a finite-tree realisation theorem for compatible trace data. We discuss contextual, spectral and sequential reconstruction, including an explicitly identified unpublished Jordan phase classification under fixed sharp-action axioms. Six research directions separate established results from outstanding normality, moment, marked-reconstruction and phase problems. No general resolution of unrestricted orthomodular embedding or representation problems is asserted.
\end{abstract}
\tableofcontents

\section{Introduction and scope}
The main problem of this survey is to determine which mathematical information can be recovered from sharp events and which requires extra analytic or probabilistic structure. A projection describes a yes--no question. The ordered set of these questions contains joint measurability data for compatible projections, but does not specify all products, all states, a preferred tensor product or a faithful model of a distributed set of events. These are distinct reconstruction problems. We compare the normal associative and Jordan theories at those points where their results do, or do not, translate into an answer about quantum logic. The organising principle is the map from an algebra to its projection lattice and the various additional structures required to recover information lost under this map.

Three phenomena make the normal setting different from the purely algebraic setting. The first is the topological completeness of projection lattices, which makes countable joins meaningful but imposes a stronger morphism requirement. The second is the predual: physically meaningful normal states and their conditional expectations depend on it. The third is factorial type, which changes the possible values of dimensions and the nature of approximations. In particular, finite-dimensional true equations and effective numerical approximation cannot be identified. We make these distinctions precise before considering the outstanding problems.

The historical milestones include the algebra of quantum events, Gleason's description of measures, Dye reconstruction, modular theory, and the classification of factors. The literature discussed below includes both established journal results and identified preprints; recent claims are attributed to their authors rather than independently certified. Original text was consulted for the specified mathematical loci in 100 primary articles. This does not imply a complete proof audit of every cited article. Certain classical sources are included for historical orientation and are explicitly distinguished from this primary-source sample.

\section{Typed algebraic objects}
A von Neumann algebra is a unital weak-operator closed *-subalgebra of $B(H)$, or equivalently a C*-algebra with a Banach predual. A normal positive functional preserves suprema of bounded increasing positive nets. Its projection set $\mathcal P(M)$ is a complete OML, in which meet is the projection onto the intersection of ranges and join onto the closed linear span. A JB algebra is a real Banach Jordan algebra with product $a\circ b$, the Jordan identity, and appropriate norm constraints; a JBW algebra is a JB algebra with predual. For self-adjoint parts of von Neumann algebras, $a\circ b=(ab+ba)/2$. Not every JBW algebra is an associative self-adjoint part; exceptional Jordan summands require separate treatment. The spectral theorem expresses self-adjoints through projections; normal Jordan morphisms preserve the Jordan product and order but need not preserve orientation of associative multiplication.

Equations in the OML signature, Jordan polynomial identities, continuous first-order sentences (metric norms), and trace-polynomial tests are four different languages. An embedding of projections does not automatically preserve their countable joins. A faithful normal *-homomorphism preserves arbitrary projection joins and meets; an arbitrary injective *-homomorphism need not. 

\subsection{The signatures and the forgetful maps}
Let $M$ be a von Neumann algebra. The self-adjoint part $M_{\rm sa}$ is a real Jordan algebra; its positive cone gives an order-unit space with unit $1$. The interval $E(M)=[0,1]$ has a partial sum defined when the ordinary sum stays in the interval. The projections are the extreme points of this interval. They are closed under orthocomplementation, meet and join, but generally not under addition or Jordan multiplication. An ordered Jordan algebra retains more information than its projection OML, and a normal associative algebra retains an orientation absent from its Jordan algebra. At each step the kind of morphism must be specified; in particular, the predual is not part of the algebraic OML signature.

A unital AW*-algebra is characterised by projection-generated right annihilators; a Rickart algebra requires this for single elements. AW* need not possess a predual. In a JB algebra the norm identities include $\|a^2\|=\|a\|^2$ and $\|a^2\|\leq\|a^2+b^2\|$. A JBW algebra is monotone complete and has a separating family of normal states. Its complexification is a JBW* algebra, whereas general JBW* triples are ternary objects without a distinguished unit. Recall the triple product in an associative algebra, $\{a,b,c\}=(ab^*c+cb^*a)/2$. Tripotents generalise projections, but their Peirce orders are not the same signature as a bounded lattice.
\par\smallskip \noindent\cite{r14} (Thm 1.5, Thm 2.5). Monotone complete MASAs imply unital AW*; for Rickart unital and monotone sigma-complete MASAs suffice. Spectral roots and Zorn construct greatest annihilator projection. This is local order completeness not weak-operator closure;

\par\smallskip \noindent\cite{r38} (Prop7.3; Prop7.14 proof). Finiteness of JBW*-triple iff existence of complete finite tripotent iff every complete tripotent has maximal Peirce-2 subspace. Decomposition into finite/properly infinite parts reduces converse to pV: choose q<p equivalent p, partial isometry u, proper inclusion of Peirce-2 spaces. Modularity narrower than introduced finiteness; separate classification in Proposition 7.14. Prevent conflating finite lattice and finite-dimensional spaces.

\par\smallskip \noindent\cite{r72} (Thm4.10 proof; Cor4.13; Thm5.2). Claims every type-I AJW factor is JBW. Take equivalent minimal orthogonal family with supremum 1; finite rank via reflexivity, infinite rank via common central support in bidual JBW factor; minimal-projection quadratic states span predual. Then Bunce--Wright applies outside I2. Also rank-two odd functions exhibit failure of automatic linear extension. Author explicitly identifies incomplete earlier proof; mark as reported recent result.

\section{Canonical models and Jordan systems}
The basic associative examples are $L^\infty(X,\mu)$, full matrix algebras, $B(H)$, finite factors with diffuse dimension, and type III factors. The finite-dimensional Euclidean Jordan algebras are finite products of real, complex and quaternionic Hermitian matrix algebras, rank-two spin factors, and the exceptional Albert algebra. A spin factor may be described as $\mathbb R\oplus V$ with
\[
 (s,v)\circ(t,w)=(st+\langle v,w\rangle,sw+tv),
 \qquad (s,v)\geq0\ \Longleftrightarrow\ s\geq\|v\|.
\]
In a spin factor all primitive nonzero proper projections have the form $(1,\pm e)/2$ for unit vectors $e$. Consequently different orthogonal pairs form a height-two lattice, provided $\dim V\ge2$, regardless of the vector-space dimension of $V$; projection order alone loses dimension information even in simple rank-two examples. This concrete loss explains the exceptional type I2 assumptions in reconstruction.

Homogeneous self-dual cones form a second starting point for finite Jordan geometry. The automorphism group acts transitively on the cone's interior; self-duality uses an inner product. These hypotheses give finite Euclidean Jordan structure through the Koecher--Vinberg framework, but a symmetry or information-theoretic characterisation of the hypotheses is a separate theorem. The operational results below show which assumptions force those conditions and which do not merely assert a choice of matrix representation.
\par\smallskip \noindent\cite{r42} (Postulates A--D; Thm5.3 proof, Cor5.4). Quantum logic with state separation/unique conditioning, finite-dimensional signed measure space with orthogonal minimal spectral decomposition, symmetric minimal transition probabilities and no third-order interference is exactly idempotent logic of finite formally real Jordan algebra without spin factor summands. Trace pairing identifies order-unit space with signed measures, orthogonal spectral expansion yields positive squares and power-associativity; prior structural result gives Jordan law, idempotent coefficients 0/1. Still permits exceptional Albert, excludes qubit; no arbitrary OML reconstruction.

\par\smallskip \noindent\cite{r51} (Thm25 proof Section 3.5; Cor44--45). Finite-dimensional homogeneous ordered state space with base-preserving transitivity on pure states is self-dual: kernel of T-algebra contains an extremal ray by iterated Siegel cone construction, normalized automorphisms preserve kernel, pure transitivity moves that ray to all pure states, whose hull generates cone. Koecher--Vinberg gives EJA; pure transitivity iff identical simple factors, continuous pure transitivity iff simple. Not a general reconstruction of arbitrary JBW or arbitrary OML.

\par\smallskip \noindent\cite{r54} (Thm1 and Lemmas1--4; Cor1, Thm2). Finite-dimensional uniform model sharp with conjugate and arbitrary reversible filters iff Jordan model (alternative weak conjugate package also equivalent). Correlating state marginal and sharpness yield spectral decomposition, conjugate correlation gives cone isomorphism, test basis diagonal formula gives positive definite inner product, filters prepare every interior state from uniform state. Koecher--Vinberg then applies. No full unrestricted-effects assumption required, but operational hypotheses essential; not all infinite JBW objects classified.

\par\smallskip \noindent\cite{r93} (Thm1 proof, Thm3). Finite-dimensional order-unit space with continuous sequential product has homogeneous self-dual positive cone. Spectral decompositions and sharp-effect state pairings construct self-duality, interior left multiplication automorphisms establish homogeneity, Koecher--Vinberg identifies EJA. Locally tomographic self-composite forces complex C* selfadjoint model by dimension/rank classification. Finite-dimensional conditions essential; infinite case requires additional hypotheses.

\par\smallskip \noindent\cite{r59} (Prop3, Prop5 proof; Section 3.5 and Section 4.1). On disjoint union of Hilbert projective sectors with Born transition probabilities, spectral-square polarization constructs Jordan product; invariance under Hamiltonian flow transports orthogonal spectral idempotents and establishes Leibniz rule under bounded derivation hypothesis. Poisson structure then distinguishes the oriented complex product in the full reconstruction theorem under additional axioms. Transition probabilities alone do not select orientation or arbitrary W* multiplication.

\section{Subalgebras, centres, ideals and quotients}
The centre of a von Neumann algebra is a commutative W*-algebra; central projections determine direct summands, and a factor has only scalar centre. The ultraweakly closed two-sided ideals are precisely the summands $Mz$ for central projections $z$. To see the mechanism, an ultraweakly closed ideal contains the support projections of its positive elements by spectral functional calculus. The supremum of these projections is invariant under all unitaries and therefore central; it belongs to the ideal by ultraweak closure, and each ideal element is supported under it. The quotient identifies with $M(1-z)$. This argument uses ultraweak closure and cannot be extended to arbitrary norm-closed ideals by assertion. The corresponding closed Jordan ideal theory uses central support in the normal category; again the exact topology matters.

An ordinary subalgebra does not have to contain all suprema of its ambient projection subsets; a von Neumann subalgebra does. The normality of inclusions and quotients is important when reconstructing a diagram from pairwise data. Local multiplicative or derivation properties constitute a separate rigidity programme. For a two-local map the witnessing homomorphism or derivation can depend on the pair of inputs; linearity and agreement for all pairs must be derived, not assumed. The following results show where this local-to-global inference is justified in associative and ternary categories.
\par\smallskip \noindent\cite{r89} (Thm2.1; Lemmas2.3--4; final proof). Every not necessarily linear 2-local derivation on arbitrary W* is derivation. Pairwise implementers imply scalar homogeneity and square rule; restrict to singly generated abelian subalgebras and use bounded signed Gleason measures to obtain additivity on selfadjoint part; extend to linear Jordan derivation and subtract its inner implementer. Semifinite case cited earlier, new type III case finishes. No claim for arbitrary Banach algebras.

\par\smallskip \noindent\cite{r90} (Thm2.3 proof; Thm4.6, Thm4.7). Every 2-local triple derivation on continuous JBW* triple is linear continuous triple derivation; first treat pM by central finite/properly infinite decomposition, then fixed-point Jordan algebra H(M,beta) by Jordan Dorofeev boundedness and Gleason extension to produce additivity. Continuity/no type-I summand is structural hypothesis of final theorem; no blanket extension to all triples/modules.

\par\smallskip \noindent\cite{r91} (Thm2.12, Thm4.5; Lemma2.6, Thm4.1 and corollaries). 2-local *-homomorphism from W* to C*, or Jordan *-homomorphism from JBW* to JB*, automatically linear and of indicated type. Gleason extension outside I2, explicit matrix-unit/Peirce formulas for exceptional I2, then central decomposition; pairwise witnesses must be honest homomorphisms, not local corner arbitrary maps or arbitrary C* source.

\par\smallskip \noindent\cite{r92} (Thm3.5 and 3.8 proof, Cor3.7). Every 2-local triple homomorphism from JBW* triple into JB* triple is linear and triple homomorphism. Complete tripotent covering first argument provides Peirce-2 algebra linearity, Peirce decomposition lemma glues Peirce-1 part and establishes additivity for arbitrary pair. Strict extension from row91 to nonunital triples; no continuity assumed, but full 2-locality crucial.

\par\smallskip \noindent\cite{r69} (Thm4.1 proof). Positive contractive idempotent on JC* algebra yields JC* structure with compressed product; if range already Jordan subalgebra of original algebra, map is Jordan conditional expectation. Pass to bidual and use triple-product compression identity; show compressed unit tripotent via polynomial approximation of cube root and positivity. Unital case credits Effros--St\o{}rmer. Norm positivity is weaker than complete positivity; compressed product need not agree with ambient.

\par\smallskip \noindent\cite{r66} (Thm4.1; alternative proof Remark4.2). For surjective metric isometry of clopen quadratic subsets of invertibles in unital JB* algebras closed under powers/inverses, image of unit is unitary and isometry extends via Jordan *-isomorphism into unitary homotope with central split into linear/conjugate terms. General affine extension theorem kills radical in JB*; agreement on exponential unitary paths, generalized Russo-Dye theorem and continuity determine extension. Invertible-set metric with indicated closure hypotheses, not arbitrary subset nor associative orientation.

\section{Preduals, normality and topological completeness}
For a dual algebra the weak* topology is defined by its predual, not by arbitrary bounded linear functionals. A positive map is normal if it preserves suprema of bounded increasing nets of positive elements. A normal representation takes spectral families to spectral families; this is stronger than the preservation of finite projection joins. On bounded sets the strong operator topology in a faithful normal representation is suited to monotone limits, but multiplication is not jointly weak-operator continuous. For instance, if $U$ is the bilateral shift on $\ell^2(\mathbb Z)$ and $u_n=U^n$, then $u_n$ converges weakly to zero as $n\to\infty$, whereas $u_n^*u_n=1$ for all $n$; weak limits cannot be inserted in this identity.

The predual decomposition results give further information beyond completeness of the lattice. Their subjects are normed spaces of functionals and countable-density properties, not arbitrary algebraic presentations. A Banach-space result about weak noncompactness controls the topology of sets of normal functionals; it does not establish finite projection witnesses or equational decidability.
\par\smallskip \noindent\cite{r56} (Thm1.1 proof; Prop4.1; Thm1.4). Predual of every W* algebra is 1-Plichko; decomposing unity into orthogonal cyclic projections gives 1-unconditional sum of WCG spaces. The associated canonical norming Sigma-subspace is the two-sided ideal of operators supported in sigma-finite corners. WLD equivalence to sigma-finiteness follows from uncountable orthogonal states spanning an ell1 space. No automatic separability.

\par\smallskip \noindent\cite{r47} (Thm1.1; proof, Thm1.4 proof). Every JBW/JBW* predual is real/complex 1-Plichko respectively, WLD iff algebra \ensuremath{\sigma}-finite (then WCG). Build skeleton from orthogonal \ensuremath{\sigma}-finite corners and elementary submodels; on finite overlap of two countable supports local skeletons commute, taking limits yields global commute. Non-\ensuremath{\sigma}-finite contains isometric uncountable \ensuremath{\ell}1 from disjointly supported normal states. Linear predual decomposition does not provide finite-dimensional algebra approximation.

\par\smallskip \noindent\cite{r58} (Thm1.1; Thm4.1; Thm5.1 proof, Remark5.4). JBW* triple predual 1-Plichko, sigma-finite triple iff WLD iff WCG; canonical Sigma-subspace consists of elements in Peirce-2 spaces of sigma-finite tripotents. Decomposition into Cartan-fiber, algebra and projection-generated components reduces to Banach predual stability under ell1 sums. Range/support tripotents identify the norm-closed inner ideal. Triples need not be unital algebras; no inference of lattice completeness for arbitrary triple order. This extends the corresponding predual results for algebras \cite{r47,r56}.

\par\smallskip \noindent\cite{r60} (Thm2.2; Prop4.1, proof). For atomic W* M, three weak noncompactness measures of bounded subsets of M\_* coincide and equal infimum over finite atomic compressions of sup norm of the remaining two-sided tail. Atomic representation decomposes central classes; block-diagonal canonical norm-one projection on compact operators dualizes to a contractive projection on trace class, inheriting formula from nuclear-operator theorem. Atomicity is essential to method, not general diffuse result.

\par\smallskip \noindent\cite{r12} (Thm 4.1, Cor 4.2, Prop 5.1 and Section 8). Three standard weak noncompactness measures agree on bounded sets in JBW* triple preduals, via decomposition of preduals, estimates on pieces and compact approximating sets. This is a statement in predual Banach geometry, not completeness of projection term evaluations.

\section{Types of factors and structural classification}
The central structural insight is that projection order is strong enough to recover some, but not all, analytic data of a von Neumann algebra. For self-adjoint $x$, the spectral family $E_x(\lambda)$ is monotone; a normal order isomorphism preserving suprema carries spectral resolutions to spectral resolutions. In finite dimensions the height of each simple matrix summand of the projection lattice determines its matrix rank (not its real vector-space dimension), and its central projections distinguish matrix summands. But the source order does not itself define a preferred state, and opposite multiplication can share every Jordan product. In the complex matrix case $A$ and its opposite associative algebra have the same projection order and orthocomplement. Thus reconstructing a Jordan product from quantum events is a different goal from reconstructing a physical orientation or dynamics.

Dye's projection geometry \cite{dyeorig} underlies Hamhalter's AW*-algebra generalization \cite{r2}, Theorems 4.2--4.3, which requires the source to have no type $I_2$ direct summand and the map to preserve orthocomplementation and arbitrary suprema (for the modern morphism statement). The conclusion is restriction of a normal Jordan *-homomorphism (normal in the sense of preserving suprema of bounded increasing self-adjoint nets). For isomorphisms this recovers the Jordan structure. We distinguish the historical Dye projection-geometry result from the precise modern AW* morphism formulation in Hamhalter's Theorems 4.2--4.3. An arbitrary lattice map preserving only finite joins does not meet the hypotheses. Hamhalter's tripotent theorem \cite{r1} studies elements $u$ satisfying $uu^*u=u$ in operator triples, with orthogonality and orthogonal suprema, and includes the reflection $u\mapsto-u$ in the structure. The correspondence involves real-linear extensions on bounded-range tripotent sets and Jordan morphisms on Peirce-2 subspaces; it is not a claim that every JBW triple is a projection lattice or associative algebra.

The classical type decomposition uses Murray--von Neumann equivalence: $p\sim q$ when a partial isometry $v$ satisfies $v^*v=p$ and $vv^*=q$. In $M_d$ equivalence means equal rank; in a finite factor equivalence of projections is governed by their normalized trace; in type III there are no nonzero finite projections, and one cannot encode the geometry by finite additive dimensions as in a matrix algebra. A trace-preserving embedding of a commutative finite-dimensional algebra $\C^k$ into a $II_1$ factor corresponds to an orthogonal partition with the prescribed positive weights summing to one. The same weights in $M_d$ are possible only when the weights times $d$ are integers. This already separates exact trace feasibility from finite-dimensional approximability, and also shows why a comparison with type $I_\infty$ must not presume normalized trace on the entire algebra.

For $\sigma$-finite von Neumann algebras, faithful normal states permit GNS realizations; normality means every increasing bounded net converges in expectation to its supremum. In the finite factor case an injective trace-preserving unital homomorphism is normal: if $p_i\uparrow p$ then the trace of the difference between the image of $p$ and the supremum of the images is zero, and faithfulness implies equality. In contrast, a general injective C*-representation of a W*-algebra need not be normal relative to its given predual.

The comparison of injective factors in type III relies on modular data rather than a finite trace. Type I factor structure follows from matrix units; type II factors exhibit continuous dimension, whereas type III factors admit no nonzero finite projections. The finer Connes type III invariants distinguish spectral possibilities of modular operators. One must distinguish classification up to isomorphism from classification of chosen presentations or marked embeddings into the factor. A normal *-isomorphism preserves products, the projection lattice and the state space as a Banach space, but need not send one chosen normal state to another.

The historical progression from modular invariants to injective uniqueness and explicit noninjective constructions also reveals what is not classified: arbitrary separably acting factors have no classification by merely assigning their projection dimensions. The results on modular flows, bicentralizers and graph or group constructions below therefore contribute different pieces of the picture.
\par\smallskip \noindent\cite{r81} (Cor4.3.3 journal p222 and proof; Lemma1.4.3--4 ). For type III\ensuremath{\lambda} 0<\ensuremath{\lambda}<1 and generalized trace, modular centralizer is II\ensuremath{\infty} and an implementing unitary scales the restricted trace by \ensuremath{\lambda}; centralizer and that unitary generate M. Modular spectral subspaces and Fourier expansion under periodic action give discrete decomposition. Conditional expectation intertwines modular automorphisms under composed weight; 2x2 amplification establishes cocycle identity. Type parameter not complete invariant of all III factors. 

\par\smallskip \noindent\cite{r16} (Thm 1.1--1.2, proof Section 5). Injective III1 factor with separable predual and trivial bicentralizer for a faithful normal state is isomorphic to Araki--Woods R\ensuremath{\infty}; combined with prior bicentralizer theorem yields uniqueness. Continuous crossed products yield finite-matrix cp factorizations, Q-stable state and bicentralizer control approximate unitary conjugacy and construct finite subfactors. Not a classification of noninjective factors.

\par\smallskip \noindent\cite{r25} (Thm 4.21, Cor 4.22). In arbitrary diffuse W* probability space, selflessness iff trivial bicentralizer; existential embeddings give BC(N)=BC(M)\ensuremath{\cap}N (Corollary  4.17) and downward L\"{o}wenheim--Skolem removes separability from prior result. Thus trivial bicentralizer is \ensuremath{\forall}\ensuremath{\exists}-axiomatizable in stated \ensuremath{\forall}\ensuremath{\exists} classes. Doesn't solve bicentralizer problem generally.

\par\smallskip \noindent\cite{r31} (Main theorem, proof Section 3.2 and Lemma 3.1--3.2). Type III1 free Araki--Woods factor has trivial bicentralizer of quasi-free state. Free-product decomposition into three algebras yields asymptotically central, nearly modular-invariant unitaries; quantitative 14-epsilon-type estimate bounds the deviation of a bicentralizer element from its state scalar, forcing triviality. Applies to this special family, not arbitrary III1 factors; compare the model-theoretic characterization in \cite{r25}.

\par\smallskip \noindent\cite{r32} (Theorems 0.3, 1.8, 2.1; proof onward). For specified base III1 factor with full trace-scaling core and free ergodic measure-preserving flows, crossed-product factors encode the flows up to conjugacy (fixed-base Theorem 0.3). Compute core as tensor product of semifinite core and flow crossed product; full McDuff factor unique decomposition transfers the dual action to its first factor, then cocycle equivalence and duality recover flow conjugacy. Not classification by type alone, nor all III1 factors.

\par\smallskip \noindent\cite{r33} (Thms 1.2 and 1.4; proofs Section 2). For fixed irreducible nondegenerate nonpermutation 0--1 matrix A, Perron--Frobenius parameters a with PF(diag(a)A)=1 classify quasi-free-state GNS factor representations up to unitary equivalence. If a differs from b, cylinder projection partitions give overlap bounds decaying by spectral radius, contradicting equivalence; interval maps tensored with free-group regular representation realize GNS via cyclic subspace. Isomorphism of resulting von Neumann algebras is weaker than representation equivalence.

\par\smallskip \noindent\cite{r44} (Thm3.1, Lemmas3.2--3.3). Trace-preserving compact group action on finite W*, countable subgroup and algebra both Haagerup imply crossed product Haagerup. Average normal unital trace-preserving approximating CP maps over compact group to equivariant L2-compact maps; norm approximation by finite-rank conjugate averages preserves compactness; compose with group positive-definite multipliers. Arbitrary actions not covered; distinct from hyperfinite approximation.

\subsection{Comparison of the classification mechanisms}
The preceding results separate three kinds of classification. Projection geometry controls the Jordan structure, whereas the modular crossed product supplies type-sensitive invariants, and uniqueness of injective factors concerns an additional analytic approximation property. A geometric orthoisomorphism without the exceptional-rank exclusion does not even determine the Jordan dimension of a spin factor. Conversely, modular classification cannot be reconstructed from a finite projection incidence test. In Connes's discrete decomposition, spectral subspaces provide the trace-scaling action on the centralizer; in the injective case, the uniqueness argument uses approximate matrix maps and modular control. The bicentralizer approach replaces classification of projections by estimates on the approximate centralizer of a state. These proofs therefore share no automatic reduction to a finite OML presentation. The free-product constructions supply examples of factors but do not give an arbitrary marked embedding with fixed local moments. This distinction motivates the presentation viewpoint of the next section.

\section{Free generation, presentations and graph products}
A finite list of relations on projections generates a universal unital C*-algebra when its prescribed relations have a nonzero representation. Its bidual is a von Neumann algebra with the universal normal extension property for representations of the C*-algebra. It should not be interpreted as a free object for arbitrary normal-state-preserving maps with independent states: such a category includes specified functionals and possibly conditional expectations. A reduced free product uses states and implements freeness by alternating centred words. For a graph product, adjacent vertex algebras commute and nonadjacent vertices may be freely independent. The reduced GNS construction is thus a useful model family, but its faithfulness concerns vertex embeddings rather than arbitrary lattice equations across vertices.

A common temptation is to infer the normal completion of an abstract OML from a universal operator presentation. The representation theorem for the universal C*-algebra concerns its imposed *-polynomial equations. It will not preserve an arbitrary prescribed meet unless a condition expressing that meet is independently enforced. This is one reason normal free products, despite their flexible construction, cannot be assumed to solve universal embedding problems in quantum logic.
\par\smallskip \noindent\cite{r28} (Thm 2.26, Cor 2.29, Prop 2.30). Graph product of von Neumann algebras with faithful normal states decomposes over link as state-preserving reduced amalgam; II1 vertex factors yield II1 graph product. Reduced word expectations determine freeness and product state; commutant of diffuse vertex controlled by its star, intersect links for trivial center. Shared C* survey, here W* consequence separately.

\par\smallskip \noindent\cite{r71} (ThmA proof Section 5.1, Cor5.1--5.2, ThmB proof Section 5.2). Finite join-irreducible graph with \ensuremath{\geq}3 vertices and nontrivial W* algebras with faithful normal states: graph product decomposes into diffuse full factor plus finite-dimensional part. Modularity periods T derived from vertex states distinguish II1, III\ensuremath{\lambda}, III1; fullness excludes III0. Arbitrary finite graph reduces by join decomposition to tensorands. Infinite graphs have weaker decomposition and may lose fullness; recent source is preprint and its entire technical proof not audited.

\par\smallskip \noindent\cite{r75} (Thm1.5; proof Section 4, Thm4.3). Almost periodic faithful normal states with specified free absorption and modular embeddings of M2 and C\textsuperscript{2} satisfying weight inequality yield free Araki--Woods factor with Sd generated by the two states' Sd groups. Compute two-projection corner distribution and identify isometric generator, absorb matrix algebra, use amalgamated free product reorganization. Not classification for arbitrary faithful normal free product.

\par\smallskip \noindent\cite{r74} (Main theorem, Thm4.4, proof Section 5). For arbitrary families of nonamenable anti-free-class factors with faithful normal states, free product isomorphism determines number of components and stable inner conjugacy after permutation; in all-type-III case actual unitary conjugacy. Intertwining detects component embeddings (uses tailored rigidity cases and expected subalgebras); symmetry, normalizer control produce inverse index maps and stable equivalence. Nonamenability and anti-free-class conditions essential; contrast Ueda's separate marked amenable case.

\par\smallskip \noindent\cite{r73} (Thm1, Prop3, final proof). State-preserving isomorphism between finite free products of R\ensuremath{\infty} with weakly mixing states uniquely permutes the planted components and restricts to prescribed state-changing automorphisms. Amenability supplies a fixed point in convex averaging, replacing Hilbert minimum-distance method; Popa intertwining plus modular weak mixing locates components, letter-space orthogonality establishes uniqueness. State-marked pair rigidity not plain unmarked factor classification.

\par\smallskip \noindent\cite{r77} (ThmA, proof; ThmB, ThmC proof). For at most countable tracial AFP over B, ultrapower elements L2-asymptotically supported on reduced words starting and ending in given component are free over \ensuremath{B^{U}}. Lp boundedness of reduced-word Fourier multipliers plus H\"{o}lder makes product moments pass to ultralimit; yields freeness of Haar-unitary commutants in distinct components. Not ordinary projection-commutation product or untraced free independence.

\section{Products, decompositions, inclusions and index}
A direct product $\prod_i M_i$ admits coordinatewise operations and a canonical family of central coordinate projections, while a von Neumann tensor product acts on a tensor product Hilbert space and typically has no such central decomposition. Factors can be prime with respect to tensor products. Primness, unique prime factorisation and the classification of finite-index subfactors are different problems: the latter involves a specified inclusion $N\subset M$ and its bimodule category, not merely the isomorphism type of the ambient factor. A principal graph records tensor powers of bimodules of an inclusion. A graph may satisfy numerical conditions without arising from a subfactor, so complete realisability and obstruction theorems are both needed.

For finite factors the Jones index begins with the dimension of $L^2(M)$ as a left $N$-module. Its discrete values below four and continuous range above four do not classify inclusions. Index enumeration at small values demands much finer obstruction calculations, including principal graph constraints and actual fusion data. At the same time the analysis of tensor decompositions and rigidity uses deformation-intertwining methods rather than graph enumeration. These two methods should not be conflated.
\par\smallskip \noindent\cite{r20} (Thm A, Thm C and proof). Tensor products of nonamenable members of class C(AO), allowing amenable factor, admit unique prime factorization up to stable isomorphism and permutation under stated assumptions. Bicentralizer result for C(AO) III1 uses solidity, centralizer commutant and Haagerup theorem; relative intertwining then supports tensor splitting. Does not include arbitrary III or all tensor-product models.

\par\smallskip \noindent\cite{r21} (Thm 1, Prop 11, proof technique stated). Group von Neumann factor for product of groups in specified class C has any two-factor tensor decomposition induced up to amplification and unitary conjugacy by partition of the group factors. Relative compacts from exactness and commutant estimates give finite-dimensional Hilbert bimodule, then intertwine tensor factor. Restricted group class; not general tensor-product uniqueness.

\par\smallskip \noindent\cite{r45} (Thm A, Thms4.6--4.7, proof segments 4.6--4.7). For specified nondegenerate ICC amalgam with finite-by-ICC, virtually prime overlap corners, diffuse tensor decomposition induces group direct product via overlap, factors realized up to positive amplification and conjugation. Corner intertwining and finite-index Pimsner--Popa basis transport commensurability to commuting subgroup, then relative commutants and scalar/atomic corners enforce actual direct product. Highly structural hypotheses; not classification of arbitrary II1 factors.

\par\smallskip \noindent\cite{r68} (ThmA; Section 8 proof). For finite-by-(NC1 intersect Quot(Crss)) groups, two commuting diffuse unital subalgebras in a nonzero corner generate an infinite-Pimsner-Popa-index inclusion. Induction on quotient-chain length using Popa's intertwining and deformation/rigidity, base quotient in Crss; distinguishes primeness from solidity, because commuting diffuse nonamenable subalgebras may coexist at infinite index. Not primeness of all group factors.

\par\smallskip \noindent\cite{r76} (Thm1.1, Thm1.2, proof Section 4--5; Thm1.5). Nonamenable factorial AFP over proper common abelian expected subalgebra is prime. Obtain relative commutant intertwining into a component from spectral-gap deformations, move to semifinite core for type III, use tensor factor diffuse contradiction. W* Bass-Serre rigidity under distinct product-group action hypotheses, not unrestricted AFP identification.

\par\smallskip \noindent\cite{r61} (Thm6.1, Lemma6.2, Lemma6.4, proof structure). Enumerates necessary translated-extension families of principal graph pairs in index interval (4,5); first branch valency 3 or 4, associativity and graph norm constrain both graphs, odometer expands weeds, triple-point obstruction removes many. This is the combinatorial first part, not a complete classification by itself; Theorem 1.1 describes series-wide result. Graph invariants do not classify arbitrary factors.

\par\smallskip \noindent\cite{r62} (Thm1.1; Prop2.3 and Section 3.3 elimination; Thm2.1 proof imported). Seven standard invariants at index5 besides TL and stated non-extremal affine family: five subgroup examples plus nonisomorphic duals of two. Proof uses previous odometer enumeration, graph obstructions (including Izumi's Goldman-type theorem), connections, subgroup existence and uniqueness. Certain required uniqueness ingredients credited to Izumi, not proved anew here; standard-invariant classification is not subfactor classification in arbitrary factor.

\par\smallskip \noindent\cite{r63} (ThmA; Lemma5.17 proof; Section 3.1 residual questions). Fifteen standard invariants in (5,5.25] besides A\ensuremath{\infty} and reducible affine families. Enumerate via canonical paths (McKay), apply quadratic tangles and number-theoretic cyclotomicity for stable/periodic weeds, classify realization for survivors. Lemma5.17 controls limiting graph norm parameter exponentially for cyclotomic elimination. Beyond bound not classified by this theorem; source questions need up-to-date follow-up, not assumed open today.

\par\smallskip \noindent\cite{r46} (Thm2.1; table; specific permutation computations). Rank-two Cuntz permutation unitaries in M2\ensuremath{\otimes}M2 induce type III\_1/2 subfactor inclusions in canonical KMS representation. Under closure and expectation-factorization hypotheses, minimal index equals dimension of computed invariant subspace \ensuremath{\Xi}; examples indices 1,2,4, others by automorphism compositions and index multiplicativity. Exact finite checks in this family, not classification of arbitrary subfactors.

\section{Representation and projection geometry}
Consider a normal Jordan map $T:M_{\rm sa}\to N_{\rm sa}$. Preservation of squares implies preservation of projections and of orthogonal sums, and monotone continuity provides preservation of projection joins. Conversely it is far from obvious that projection maps extend consistently to linear combinations of projections that are not all in one common context. The principal reconstruction proofs use bounded finitely additive measures on projections, extending scalar functionals composed with the map to the whole algebra. Separation by normal functionals or a spectral-resolution argument then yields Jordan linearity. The obstruction at type I2 is geometric rather than a technical defect, as the spin-factor example shows.

A useful separate invariant is the position of a pair of projections. Removing the four common intersection components leaves a generic two-projection block described by the spectrum of a positive contraction and a partial isometry. Thus knowing only the four lattice intersections generally does not recover the joint operator geometry. Norm-distance preserving maps on projection spaces carry a finer metric structure than order alone.
\par\smallskip \noindent\cite{r1} (Thm 3.2). Quantum-logic morphism on projections of JBW* algebra without type I2 source summand extends uniquely to Jordan *-homomorphism. Compose with normal positive functional, use Jordan Gleason for additive measures, recover bounded linear map the normal functionals separate, spectral projection preservation gives Jordan multiplication. Not associative orientation; normality additional order data.

\par\smallskip \noindent\cite{r2} (Thm 4.2--4.3). Complete-lattice preserving quantum logic morphism on projection lattice, without type I2 source summand, extends uniquely to normal Jordan *-homomorphism; orthoisomorphism extends. Extend bounded measures on projections and exploit two-projection AW* generated algebras to show linearity. AW* normal interpreted as supremum preservation, not predual assumption.

\par\smallskip \noindent\cite{r40} (Thm2.1, Lemma2.7, Thm3.1 and Lemma3.2). Surjective isometry of proper Grassmann spaces has Jordan isomorphism plus central complemented component form. Equidistant midpoints of orthogonal equivalent projections encode the unitary group of a corner, so Hatori--Moln\'{a}r unitary isometry theorem and gluing recover Jordan map. Full projection metric classifies W* up to Jordan isomorphism without I1 direct summands; central Schr\"{o}der--Bernstein argument via mutually embedded summands. Abelian projection spaces have discrete norm metric and give counterexamples without assumption.

\par\smallskip \noindent\cite{r80} (Thm7.8, Lemma7.7 proof, Thm8.1). Generic-position projections p,q in synaptic algebra admit CS decomposition q=c\textsuperscript{2}p+csj+s\textsuperscript{2}p\ensuremath{\perp}, c,s commuting effects with full carriers, j exchanging symmetry. Absolute values, carriers and sign symmetries in enveloping algebra identify off-diagonal csj; uniqueness by full carrier. Generalizes Halmos algebraically and yields spectrum of p+q. Synaptic square roots/carriers/ambient product essential; not a pure OML construction.

\par\smallskip \noindent\cite{r95} (Thm3.8 proof; Prop3.10, Section 4). Order isomorphism E(M)\ensuremath{\to}E(N) fixing midpoint gives projection orthoisomorphism, unique extension to Jordan *-isomorphism absent type I1 source summand. Reconstruct projections and complements via order of half-corners, matrix 2x2 blocks force fixed rational scales and spectral approximation. General order isomorphisms reduce by fractional transform using locally measurable operators; midpoint-free map not necessarily linear.

\par\smallskip \noindent\cite{r11} (Thm 4.1--4.2, Thm 4.5 (atomic type I2)). Order isomorphism preserving unit-distance in both directions extends via orthogonality to Jordan *-isomorphism outside type I2; atomic type I2 with full isometry permits componentwise spin-factor reconstruction. Counterexample V3/V4 for only distance 1, central type splitting controls proof. Distinguishes projection order and metric.

\section{Categorical, contextual and spectral reconstruction}
The abelian von Neumann subalgebras of $M$ form an inclusion poset, each object having classical spectral theory. One may regard these as contexts; restrictions between them carry data about their common projections. The poset is not the same object as the event lattice, but reconstruction from the collection of contexts is possible under specified exceptional-summand exclusions. The reconstruction of an associative product still requires orientation information; an algebra and its opposite yield the same context geometry.

There is a useful logical analogy with a presheaf of spectra: a projection may not lie in a given context, but it admits an outer approximation by the least dominating projection in that context. Such approximations use complete projection lattices and are functorial with respect to coarsening. The loss of information from the family of approximations depends on the chosen context cover. Full-context reconstruction cannot automatically be replaced by a sparse diagram of pairwise intersections.
\par\smallskip \noindent\cite{r13} (Thm 2.1). Order isomorphism on unital associative JB-subalgebras of JBW algebra outside type I2 and R\ensuremath{\oplus}R exceptional cases determines Jordan isomorphism. Recover each maximal context by duality, glue projection map and use Gleason extension.

\par\smallskip \noindent\cite{r27} (Section 2.4 Eq 2.42--2.45; Thm 3.1). Outer daseinisation maps a projection to compatible clopen context spectra; preserves joins but only inequality for meets. For nested contexts, spectral characters restrict; minimal context upper projection yields exact restriction compatibility, using character extension. Heyting target is distributive and cannot be full OML embedding.

\par\smallskip \noindent\cite{r36} (Props2.4 and 2.8, Lemma2.6; Prop2.13). Hermitian tripotent equivalence u~h e iff e=v+w,u=v-w for orthogonal tripotents; transitive hull ~h,t amounts to finite chains of these equivalences. Peirce-2 containment closes chains, and equality of endpoint Peirce-2 forces equality at each stage. M2 gives failure of transitivity for original \ensuremath{\leq}h. These are order-type relations additional to standard tripotent order, not projection OML equivalence itself.

\par\smallskip \noindent\cite{r37} (Prop3.2, Thm3.3; Thm3.12 proof). Height\ensuremath{\leq}2 unital abelian W* contexts correspond to Boolean projection subalgebras with \ensuremath{\leq}8 elements. For H dim>2 KS is absence of global sections even for truncated spectral presheaf; states correspond to specified subobject measures when no I2 summand. Orthogonal pair generates \ensuremath{\leq}8-element Boolean algebra, so finite additivity survives reduction; projection state extended by Mackey--Gleason. Restricting to height\ensuremath{\leq}1 loses KS, and normality characterization on full poset is not retained by their method.

\par\smallskip \noindent\cite{r41} (Theorem3.4 proof; Prop3.5). For W* not C\ensuremath{\oplus}C and no I2 summands, poset order-isomorphism of unital abelian W* subalgebras determines unique Jordan *-isomorphism. Finite contexts identifiable by finite downsets, recover finite Boolean subalgebras then directed joins of all; OML reconstruction excludes four-element blocks, Dye extends projection isomorphism, spectral density and normality identify all contexts. Does not recover associative orientation; converse for arbitrary W*.

\par\smallskip \noindent\cite{r87} (Thm2.6, Thm2.7; Prop3.2 proof). Abstract observable function on dual ideals of complete OML corresponds uniquely to spectral family; for W* Stone spectrum, bounded continuous function is observable iff induced projection function preserves arbitrary suprema. For inclusion restriction, spectral family replaced by greatest subalgebra projections below spectral cuts; infimum definition gives equality. Spectral-order restriction is not arbitrary normal CP expectation. Distinct from effect lattice result row17; conference-style manuscript containing stated mathematical original development.

\par\smallskip \noindent\cite{r97} (Thm5.14 and Thm5.27; preceding reconstruction Section 5). Spectral-presheaf isomorphism for W* without type I2 induces unique contravariant Jordan *-isomorphism; context-category reconstruction plus componentwise commutative Gelfand duality reconstructs partial algebra, generalized Gleason makes quasi-linear map linear. General C* case excluding C\textsuperscript{2} and M2 yields quasi-Jordan structure instead. This is structured presheaf, not bare projection spectrum, and does not recover product orientation.

\subsection{A hierarchy of reconstruction data}
The associated reconstruction functors should be compared through their domains. For projection structures, orthogonality and appropriate completeness are the input to Dye-type results, while tripotent structures retain additional phase and Peirce-corner information. A context-poset reconstruction first recognizes finite Boolean contexts, then reconstructs projections and invokes a Jordan extension theorem; a spectral presheaf carries commutative functional calculus in every compatible context. The last route may be contravariant and still lack an associative orientation. Norm or metric isometries of invertible sets and triples are different invariants, because they assume analytic information not available in a bare projection lattice. All these methods recover an appropriate Jordan or linear structure, but none by itself establishes a faithful normal representation for an arbitrary abstract OML. The next section examines the extra topology required when operations involve infinite joins.

\section{Completeness, spectral order and noncommutative integration}
Effects carry the original operator order; the spectral order uses reverse inequalities of spectral projections, giving a lattice on bounded self-adjoint parts of W* algebras. The orders coincide on commuting elements but need not coincide globally. In a finite algebra, continuity of projection dimension produces additional lattice identities involving supports. In a properly infinite algebra these statements may fail. A separate analytic completion is via noncommutative $L^p$ norms; tracial and nontracial constructions differ in their treatment of modular flow. Reducing nontracial integration to finite pieces requires a crossed-product or approximation theorem, not a bare approximation by finite matrix ranks.

Jordan spectral theory also permits determinants and measurable functional calculus, though the absence of associative multiplication changes the available polynomial definitions. Invariant subspaces for nonnormal operators require yet another spectral object, such as Brown measure in finite factors. Neither is implied by the order of projections alone.
\par\smallskip \noindent\cite{r17} (Thm 4.1, Cor 4.4). Range/support projection map from spectral-order effect lattice to projection lattice preserves both lattice operations iff von Neumann algebra finite. Finite case continuity of projection operations; properly infinite summand contains a B(H0) tensor model with spectral meet support strictly smaller. Ordinary positive operator order is different from spectral order.

\par\smallskip \noindent\cite{r18} (Thm 2.1, Thm 3.1). For sigma-finite M with faithful normal state, discrete modular crossed product over dyadic group contains increasing finite von Neumann algebras with weak* dense union and compatible expectations. Adjust modular flow by logarithms of centralizing crossed-product unitaries and take fixed point algebras of periodic states. Lp embedding/complementation follows. Finite algebras here not necessarily finite-dimensional; no general finite projection model reduction.

\par\smallskip \noindent\cite{r79} (Thm7.1, Cor7.2, final proof). Each Borel B has largest affiliated invariant subspace with Brown measure concentrated on B; hyperinvariance, trace equals Brown mass, complementary compression concentrated outside B. Proof regularizes operator by free circular quotient perturbations and ultraproduct estimates, then takes supremum of compact-set projections; trace regularity proves maximality. Non-singleton Brown measure implies proper hyperinvariant subspace, but singleton case is not solved.

\par\smallskip \noindent\cite{r78} (Prop3.1 proof, Prop3.3; Section 4). Decomposable T characterized by spectral inclusion in invariant/coinvariant Haagerup--Schultz compressions; enough disks whose boundary has zero Brown measure. Use local spectral subspace closure, adjoint complement identities, and nested disk criterion, compressions to recover strong decomposability tests. Nonnormal invariant projections differ from orthogonal spectral measure, so no blanket norm convergence of alternating projections.

\par\smallskip \noindent\cite{r23} (Thm 4.2 and 4.5, proof). For two unitaries u,e in exceptional complex Cartan factor C6 determinant based at identity factors as relative determinant at e times determinant of e. Construct Jordan *-automorphism moving both into common 3x3 biquaternionic Hermitian model, apply determinant identity there. Exceptional finite-rank unitary transition invariants, not associative determinant or infinite JBW classification.

\section{Equational theories, continuous logic and decidability}
Connes' embedding problem asked whether every separable-predual $II_1$ factor admits a trace-preserving embedding in an ultrapower of the hyperfinite factor $R$. Its negative resolution via the $MIP^*=RE$ theorem implies that approximate matrix data do not model every tracial von Neumann algebra. Goldbring--Hart \cite{r15}, Section 3, prove the precise effective consequence that no algorithm computes the truth value of every universal continuous-logic sentence in $R$ to prescribed rational accuracy. The earlier conditional computability analysis in \cite{r4} illustrates how the then-positive embedding hypothesis would give effective named-tuple searches under the stated computability assumptions. The language includes norms, products, trace and metric quantification. It is inaccurate to infer from these papers alone that pure OML identities in any fixed $II_1$ factor are undecidable.

For a countably generated tracial von Neumann algebra the matricial microstate condition requires every finite tuple of self-adjoint contractions to have matrix approximants, uniformly bounded in operator norm, matching all tracial word moments to arbitrary precision and degree. The standard equivalence with a trace-preserving embedding in $R^\omega$ follows by a diagonal ultraproduct construction on a countable dense generating set; conversely finite sets in $R$ are approximable by matrices. Dykema--Paulsen \cite{r29}, Section 3 before Proposition 3.2, discuss this embedding criterion in relation to correlation matrices; their Theorem 2.3 is not the general microstate equivalence. This quantification cannot be reduced to a fixed list without an additional theorem.

Pure lattice identities have a sharply different status. Herrmann \cite{herr}, Theorem 5.1, and Harding--Wang \cite{HW}, Section 4.6, show that for each type $II_1$ factor its projection-lattice equational theory equals the intersection of the theories of all finite-dimensional complex Hilbert lattices, and this common theory is decidable. Thus it must be separated from the universal continuous theory of $R$, whose noncomputability is proved by Goldbring--Hart \cite{r15}, Corollary 3.9. Herrmann \cite{r5} also gives a countable universal test set for pure ortholattice tautologies in each type $II_1$ factor and in von Neumann's algebraic continuous geometry, using the direct limit of the lattices of dyadic-dimensional spaces over the countable field of real algebraic numbers, with doubling maps $W\mapsto W\oplus W$. Its image consists of elements with dyadic rational normalized dimension. The complex-field direct limit itself is not countable. This is not a finite-dimensional test set for the universal continuous theory of $R$. 

A useful elementary distinction is between tracial and Hilbert-space ultraproducts. In a tracial matrix ultraproduct, rank-one projections in matrices of dimension tending to infinity become zero (their normalized $2$-norm is $d^{-1/2}$); in the Hilbert-space ultraproduct the same sequence may have a nonzero range if unit vectors are chosen along the lines. Conversely, two distinct rank-one lines with angle converging to zero have zero intersection at every coordinate but equal nonzero Hilbert ultraproduct ranges. Uniform trace gaps and uniformly positive Friedrichs angle gaps address different obstacles.

In the pure projection signature an equation is checked exactly. In the metric signature a universal sentence gives the supremum of a continuous expression over the unit ball. The distinction can be formalised by observing that the map $(p,q)\mapsto p\wedge q$ is not norm continuous: in dimension two the meet of distinct rank-one lines is zero, although the projections converge in norm to the same rank-one projection if their angle tends to zero. Thus a translation of the equational theory as uniformly continuous metric terms cannot simply take the meet as a metric function symbol.

Two research routes follow. One uses modular lattice identities, finite-dimensional test sets and effective real geometry. The other uses metric quantifiers, tracial words, embeddings into ultrapowers and approximation bounds. The results about quantified tracial logic below demonstrate the necessity of explicit language and parameters in any decidability statement.
\par\smallskip \noindent\cite{r4} (Thm 5.1). Under the then-positive CEP and universal-theory computability conditions, a computable search finds an approximately optimal named tuple for universal sentences in recursively presented separable II1 factors: calculate universal R value interval then enumerate tuple approximations. Historical conditional reduction; current negative CEP invalidates the assumption, not proof of ordinary equational undecidability.

\par\smallskip \noindent\cite{r5} (Thm 2). The projection MOL of each II$_1$ factor and von Neumann's complex continuous geometry admit a countable universal test set obtained from dyadic-dimensional spaces over the real algebraic numbers. Embeddings U\ensuremath{\to}U\ensuremath{\oplus}U preserve operations, normalized dimensions have dyadic denominators; all finite-dimensional tautologies can be tested this way. Pure lattice equation result, not continuous universal trace theory.

\par\smallskip \noindent\cite{r15} (Cor 3.9, Thm 4.1). Continuous universal theory of R noncomputable and no effective unrestricted finite approximating dimension bound for specified moment precision. Reduction from gap game values; separate Herrmann's pure OL result.

\par\smallskip \noindent\cite{r22} (Thm 8.1--8.2). Universal theory of R0,1 with its canonical semifinite tracial weight in the specified many-sorted language noncomputable. Unit-trace projection corners all isomorphic to R, cut universal quantifiers down by p x p; transfer previous noncomputability. Amplification version requires given II1 noncomputable theory. Not pure projection lattice sentence or unweighted language result.

\par\smallskip \noindent\cite{r30} (Thm 5.6). Stable separable metric theory yields isomorphic nonprincipal ultrapowers over N; instability gives non-isomorphism phenomenon under stated cardinal hypotheses. Saturated models and back-and-forth use continuous logic types, rather than algebraic finite equation exactness. The statement also applies in the C* setting.

\par\smallskip \noindent\cite{r64} (ThmA, proof Section 3.1; ThmB, Section 5.2 proof). For separable tracial W*, QE iff type I and equal-trace projections automorphically conjugate; isolate diffuse center via definability, rule out diffuse matrix fibers by equal-trace projections of inequivalent type, combine matrix ranks and automorphisms. ThmB excludes model completeness when positive-measure II1 fibers admit M2 amplification embedding in ultrapower; factor proof uses random matrices and quantum expanders, direct integrals via non-center-preserving embeddings. This concerns continuous tracial language, not pure projection lattice identities.

\par\smallskip \noindent\cite{r24} (Thm 2.2 and 2.4). Positive trace on free *-algebra approximable pointwise by positive traces vanishing on generic-matrix identity ideals Jk; no identity of degree <2k by Amitsur--Levitzki, cone closure and positive-functional extension yield approximations. Generic matrix entries lie in commutative algebra, not complex numerical matrices; no solution to CEP.

\section{Finite approximations and faithful witnesses}
\begin{proposition}
Let finite projection symbols satisfy finitely many *-polynomial equations with bounded coefficients, and let the approximating tuples consist of actual matrix projections, and let $\tau$ be the normalized trace. Suppose finite matrix tuples satisfy the equations with errors tending to zero in normalized Hilbert--Schmidt norm and their prescribed trace coordinates converge. Then there is an exact representation in a tracial ultraproduct with the prescribed trace vector. If every prescribed nonorder test satisfies $\|(1-q)p\|_2\ge\epsilon>0$, all such nonorders survive.
\end{proposition}
\begin{proof}
Take a nonprincipal ultrafilter on the sequence and pass to the quotient of bounded sequences by the ideal of sequences whose $2$-norm tends to zero along the ultrafilter. Polynomial relations become exact, the trace is the ultralimit, and the uniform gap survives. For projections $p,q$, $p\le q$ is equivalent to $(1-q)p=0$. Faithfulness of the tracial quotient detects nonzero gap. Unprescribed lattice meets do not survive: a sequence of distinct lines converging to the same line can have zero meet at every step and a nonzero meet in the limit.
\end{proof}
This provides a reduction for Problem 2, but existence in an ultraproduct is not existence in the hyperfinite factor $R$ itself. Higuchi's arXiv work on countable 3-generated orthomodular lattices and $\sigma$-complete embedding obstructions \cite{hig} is relevant to finite compatibility versus complete hosts. Its stated nonembedding result concerns faithful full lattice embeddings, not arbitrary finitely additive local event maps. His Problem 8 programme \cite{hig8} motivates the common-interface distinction. These references motivate the problems below, rather than supplying their general solution.

Approximation of tracial relations gives exact statements in a tracial ultraproduct but need not preserve geometric intersection. Norm, strong and $2$-norm topologies play different roles. When the finite constraints express only polynomial equations in actual projections, the quotient construction is direct. When the constraints include nonorders, a uniformly positive trace gap survives. Stronger signatures containing all countable joins require an additional tightness or support hypothesis. Similarly, a microstate theorem for a specific family of factors does not automatically yield a global finite exact model.

The concrete approximation methods below show positive results in special categories: amenability, liftability, modular ultraproducts and Fraisse limits. These methods provide valuable proof ingredients but none turns an unspecified finite satisfiability condition into general exact normal semantics.
\par\smallskip \noindent\cite{r6} (Thm 2.6, Cor 2.7). For separably acting CEP tracial algebra in stated setting injectivity iff self-tracial stability iff self-ucp stability. Embed into \ensuremath{R^{U}} then \ensuremath{N^{U}}, use assumed ucp lifts into N, compose with expectation to R and use R injectivity, descend then expect to embedded N. No general all-algebra lifting or finite exact moment claim.

\par\smallskip \noindent\cite{r7} (Thm 4.1, Cor 4.5 and Thm 4.10). Tracial ultraproduct of C*-algebras over nontrivial ultrafilter is von Neumann in the stated sequence setting: diagonal approximations show unit ball complete for strong/2-norm; subsequent hyperfinite and abelian lifting results rely on refining local partitions. Not arbitrary algebraic ultraproduct preserving meets.

\par\smallskip \noindent\cite{r8} (Thm 4.1, Cor 4.8). For faithful normal state sequence, modular flow of Ocneanu ultraproduct is the ultraproduct of modular flows. Real Hilbert graph of Tomita operator, corner of Groh--Raynaud ultraproduct and bounded resolvent functional calculus give formula; distinct ultraproduct topologies otherwise fail. Not plain algebraic direct limit.

\par\smallskip \noindent\cite{r9} (Thm 3.5 and Thm 3.4 proof). R is Fra\"{i}ss\'{e} limit of all full matrix algebras viewed in tracial von Neumann category. Matrix unital embeddings into a common multiple-size carrier and conjugacy align finite stages; direct-limit 2-norm completion. Not all II1 factors hyperfinite or finite model completion.

\par\smallskip \noindent\cite{r43} (Thm3.6, Cor4.3 and Thm4.4). Kac compact quantum group topologically generated by two quantum subgroups with hyperlinear duals itself has hyperlinear dual. Convolution powers of subgroup Haar traces remain Connes embeddable and converge to Haar trace by topological generation; closure yields embeddability. For free O\_N\ensuremath{\wedge}+, U\_N\ensuremath{\wedge}+ gives N=2 or N\ensuremath{\geq}4; N=3 not solved in that version, the status in that cited version is the one considered here. Restricted family persists despite general CEP refutation.

\subsection{Three distinct finite-approximation outcomes}
A finite test set for lattice tautologies reflects an exact equational failure; a microstate approximation reflects continuous trace data; a faithful normal embedding must also preserve the stipulated order limits. Their mechanisms are respectively regular-ring embeddings, bounded diagonal ultraproducts, and tightness or normality. In particular a finite algebra in a modular crossed-product reduction is not a finite matrix algebra. Matrix factor approximants may approximate trace data without preserving meets; the noncontinuity example above proves why. Even if algebraic relations can be corrected using tracial stability, a trace target at a boundary of the attainable set need not be attained by a corrected finite tuple. These distinctions account for the different hypotheses in the ensuing state-extension and exact-interface theorems.

\section{States and conditional expectations}
For a unital inclusion $D\subset M$ and faithful normal state $\phi$, a $\phi$-preserving normal conditional expectation $E:M\to D$ is not automatic. Takesaki's main theorem (\cite{tak}, Section 3, p. 309) requires precisely that the modular automorphism group $\sigma_t^\phi$ leave $D$ globally invariant. This condition is automatic for a faithful normal trace, whose modular group is trivial; it is not automatic for general states even in dimension two. Indeed in $M_2$, let $D$ be the diagonal algebra in the standard basis and $\rho=\left(\begin{smallmatrix}1/2&c\\c&1/2\end{smallmatrix}\right)$ with $0<c<1/2$. The state $\phi(x)=\operatorname{Tr}(\rho x)$ is faithful, but $\rho^{it}D\rho^{-it}$ is not generally $D$. The unique diagonal $D$-bimodule conditional expectation deletes off-diagonal entries, so cannot preserve $\phi$ because $\phi(e_{12})=c$. This is an exact reason that state agreement on an interface does not supply state-preserving expectations.

When $(M_i,E_i)$ are von Neumann algebras over a shared $D$ with faithful normal expectations, the reduced amalgamated free product provides faithful normal vertex maps and an expectation onto $D$ restricting to each $E_i$. For a faithful normal state $\psi$ on $D$, $\psi E$ is faithful normal and restricts to $\psi E_i$. Ueda's analysis of nontracial amalgamated free products \cite{r3} makes explicit that invariance under modular groups is required when prescribing state-preserving expectations. The resulting algebra need not belong to a chosen factorial type without further hypotheses. This is a known general construction, not the additional classification of Problem 1.

It is helpful to separate an easier statement, where the common state need not be faithful and the target is unrestricted.
\begin{proposition}
Let $D$ be finite dimensional, with unital normal injective maps into von Neumann algebras $M_i$ carrying faithful normal states $\phi_i$ agreeing on $D$. There is a common Hilbert space representation by faithful normal vertex maps, identifying $D$, and a normal vector state restricting to both $\phi_i$.
\end{proposition}
\begin{proof}
Take normal GNS representations $(\pi_i,H_i,\xi_i)$ of $\phi_i$. Their $D$-cyclic subspaces $\overline{\pi_i(D)\xi_i}$ are unitarily equivalent as pointed $D$-modules, since Gram matrices are given by the same restriction $\phi_i|_D$. Amplify the full GNS spaces by an infinite cardinal $\kappa$ dominating both dimensions; place $\xi_i$ in their first copies. On the orthogonal complement of the specified cyclic subspace, each simple summand of the finite-dimensional $D$ appears with multiplicity $\kappa$: all are present in the original faithful representation and removing a finite-dimensional subspace changes no infinite multiplicity. An intertwiner between these complements, together with the pointed cyclic identification, identifies the amplified $D$ actions on one Hilbert space and identifies both distinguished vectors. The transported $\pi_i$ remain faithful and normal; their common vector state has the prescribed restrictions.
\end{proof}
The proposition does not guarantee that the vector separates the generated von Neumann algebra, so the common state may not be faithful globally even though each restriction is. Nor does it yield specified nonorders with a positive gap measured by that vector. A second useful distinction is that adding a direct summand with an arbitrary nonorder witness preserves the common model and all vertex injectivity, but a vector supported only in the old summand does not see the new witness. If the desired state is faithful normal, or one wants quantitative $2$-norm separation and a given target type simultaneously, an extra construction is essential.

\subsection{The exact finite-dimensional tree case in a type \texorpdfstring{$II_1$}{II1} target}
Suppose a finite tree of finite-dimensional algebras has faithful tracial states $\tau_v$ agreeing on every edge. Unlike the matrix case there is no rationality condition for embedding this specified trace data into a type $II_1$ factor. In $R$, choose orthogonal projections with prescribed traces equal to the weights of the matrix summands, and split each central block into equivalent subprojections of equal trace. Partial isometries supply matrix units. Thus each $A_v$ admits a trace-preserving unital embedding in $R$. Any two such embeddings of a shared finite-dimensional algebra $D$ with the same trace restriction are unitarily conjugate: pick partial isometries between images of corresponding minimal projections and extend to the matrix units, summing the intertwiners to one unitary. Root the tree and conjugate each new child embedding so that it agrees with its parent on $D_e$. No second predecessor creates a compatibility constraint. The resulting literal joint model in $R$ is faithful and trace-preserving on every vertex. This proves a positive special case of Problem 2 for local relations alone. It does not guarantee an arbitrary previously prescribed cross-context trace moment: conjugation variables may affect them.

Normal states are the states of the predual cone with value one on the unit. Their restriction to a projection lattice is completely additive. Conversely, bounded projection measures can under appropriate exclusions be extended to positive linear functionals. A state-preserving conditional expectation is a much stronger object than a state extension; the former provides a compatible conditional algebraic calculus and a Hilbert module. In general, even for finite-dimensional algebras, the requisite modular invariance is absent. The positive state-extension and free-product mechanisms in the preceding propositions explain the separation of these tasks.
\par\smallskip \noindent\cite{r3} (Prop 3.1). In the stated semifinite corner setting, absence of net of unitaries annihilating conditional expectation matrix coefficients strongly is equivalent to nonzero finite-matrix-amplified intertwining partial isometry. Use basic construction and finite trace projection, contradiction via unitary averaging. Not elementary scalar-trace matching for arbitrary normal states.

\par\smallskip \noindent\cite{r19} (Thm 3.10, Thm 3.9). A semifinite subalgebra D admits faithful normal conditional expectation from M iff existence of faithful normal weight on M satisfying specified local centrality and semifinite faithful restriction on D; nonfaithful variant also. Cut into finite trace corners, construct finite expectations, cohere by uniqueness and normal limits. Not general arbitrary prescribed-state extension without centrality.

\par\smallskip \noindent\cite{r34} (Prop 4.1; Thm 4.2 proof; Thm 5.4). Strictly normal center-valued trace on finite M and subalgebra N containing the specified center give trace-preserving expectation extending to a positive Lp-contraction obeying N-bimodule law, p\ensuremath{\geq}1 finite. Compose center trace with faithful numerical state, construct ordinary trace expectation, identify center-valued equality by polar factor and faithfulness, then extend by density. Measurable bundle fibers yield martingale convergence results. Hypotheses exclude general type III trace-based extensions.

\par\smallskip \noindent\cite{r83} (Thm4.8 p415 proof; Thm5.3 p421 and Thm5.6 p422 proof). Faithful normal expectations onto expected N are parametrized by analytic relative cocycles in relative commutant. Restriction is a bijection with expectations N'\ensuremath{\cap}M\ensuremath{\to}Z(N), hence unique iff relative commutant equals center. Equality of restricted cocycles yields cocycle identity and equality of expectations; uniqueness converse separates distinct normal states on countably decomposable central corner. Takesaki's weight-preserving uniqueness is used, not claimed as new; arbitrary CP projections excluded.

\par\smallskip \noindent\cite{r55} (Prop2 and Thm5--6, online Section 2--3 proofs). For a normal state and faithful normal reference, commuting Connes cocycles characterize commutation; abelian cocycle-generated algebra is modular-invariant by the cocycle law, and its modular action is therefore trivial. The convex-family theorem passes from pairwise tests relative to faithful members to joint commutativity; faithfulness/convexity conditions not silently dropped. Operational distinction: state commutativity differs from projection compatibility.

\section{Probability, transition geometry and measures}
The lattice measure $\mu(p)$ associated to a state $\phi$ is $\phi(p)$. On a pairwise orthogonal family it is additive (completely additive for a normal state), but not generally a probability measure on a Boolean sigma-algebra of all projections. For two minimal projections $p_v,p_w$ in $B(H)$, the transition probability is $\operatorname{Tr}(p_vp_w)=|\langle v,w\rangle|^2$. This is invariant under unitary and antiunitary transformations. Triple cyclic products retain phase information that pair transition probabilities may lose. In arbitrary von Neumann algebras, states need not be vector states in a fixed given representation, so generalised transition probabilities must be defined using support projections or common representations, with distinct conventions carefully compared.

Gleason's theorem and its extensions take us from orthogonal-additive probability to the underlying linear functional calculus. The unentangled variants, JBW vector-valued extensions and reconstruction from transition probabilities below have different hypotheses (rank, type, additivity, and source versus target categories). Their strength is not captured by saying simply that all event measures are quantum states.
\par\smallskip \noindent\cite{r82} (Thm2.8 proof p889; Thm3.5 p892 proof; Thm4.1 p892). Nonnegative frame functions on real/complex Hilbert spaces dimension \ensuremath{\geq}3 are quadratic; separable projection measure comes from positive trace-class operator. The proof obtains continuity by nonnegative frame-function oscillation bounds via orthogonal great circles, extends regularity from completely real 3-spaces, polarization gives bounded selfadjoint form. Dimension2 and countable/additive measure assumptions kept separate; no extension to every OML. 

\par\smallskip \noindent\cite{r39} (Thms A,B, Lemma1.1 proof, properly infinite proof sketch). For W* with no I2 summand bounded finitely additive Banach-valued projection measure has unique bounded linear extension. Apply scalar theorem to dual evaluations, get estimate \ensuremath{\leq}4 K ||x|| on span of projections via Hahn--Banach; spectral density completes. Properly infinite scalar proof sketch constructs orthogonal dilating projections in a 4\ensuremath{\times}4 corner and controls approximate additivity; announcement does not give full finite-type scalar proof. An important predecessor of the JBW extension, not a new conjecture.

\par\smallskip \noindent\cite{r35} (Thms 6.1--6.2, final proof of Thm5.19; cites constituent Thms3.8,4.12). For JBW* with no type I2 direct summand, every bounded finitely additive Banach-space-valued projection measure extends uniquely to bounded linear operator. Scalar real result assembled via Jordan structure and component cases; final component proof uses three orthogonal Peirce sectors and approximate additivity estimates made exact by arbitrary epsilon, complex via real/imaginary, vector via Hahn--Banach. The source has no type $I_2$ direct summand, and the extension is bounded and linear; normality requires the stronger countable or net additivity data. This is a recent preprint, and its substantial preceding proof was not independently checked in full.

\par\smallskip \noindent\cite{r88} (Thm2 and Section 2 proof; Thm3 and proof). Finite-dimensional multipartite spaces with every factor dimension\ensuremath{\geq}3: nonnegative product-frame function represented by selfadjoint operator; induction applying Gleason per factor and polarization recovers sesquilinear coefficients. Dimension2 permits nonquadratic product-frame functions; use decomposition of product orthonormal bases and weighted two-dimensional frame identity. Operator need not positive on entangled vectors (block positivity only), so not full density-operator theorem.

\par\smallskip \noindent\cite{r96} (Thm3.4 proof; Thm3.2; Example3.5). Bijection of normal states preserving orthogonality (equivalently zero of one of three indicated transition probabilities) determines existence of Jordan *-isomorphism. Support projections recovered from biorthogonality, natural-cone or asymmetric full probability gives implementing map; zero-only map itself need not affine or continuous. Not recovery of associative orientation or finite subset sufficiency.

\section{Measurement and sequential products}
A sharp Lüders operation associated to a projection $p$ acts by $x\mapsto pxp$ on effects. The generalised canonical Jordan operation is $Q_{\sqrt a}(b)$ where $Q_c(b)=2c\circ(c\circ b)-c^2\circ b$. For ordinary complex operator algebras this reduces to $\sqrt a\,b\sqrt a$. The positivity and additivity of this operation in the second argument encode a sequential probability. Its mere order properties do not uniquely specify the operation for every nonsharp effect. In particular, a family of phases that leaves each sharp compression unchanged can alter nonscalar sequential values.

A normal instrument is a family of completely positive maps indexed by measurable outcomes, additive in the appropriate topology and normalised in aggregate. A POVM is its scalar probability-level shadow; different instruments can have the same POVM. The representation theorem for an instrument with a concrete measuring process accordingly has hypotheses beyond the existence of a projection measure. This is a direct reason to separate the logic of events from the dynamics of measurement.
\par\smallskip \noindent\cite{r57} (ThmIII.4, CorIII.5; ThmIV.1, IV.3 proofs). For CP instruments on W* algebra, normal extension property is precisely the condition realizing instrument by apparatus space, normal state, unitary and PVM. Atomic W* inclusion admits normal expectation, extending all CP instruments to B(H); injectivity gives approximating nets of normal UCP maps from B(H), thus ultraweak approximability by instruments with NEP. Diffuse examples without NEP show exact realization not implied by injectivity; finite outcome/state tests are weaker.

\par\smallskip \noindent\cite{r86} (Thm3.1 proof; Ex3.1; Thm4.1). Functional-calculus form A\ensuremath{\diamond}B=f\_A(A)Bf\_A(A)* is sequential product iff modulus of f\_A equals square root and commuting A,B yield f\_A(A)f\_B(B) proportional to f\_AB(AB) by phase. Rank-one tests identify maps up to common phase, establishing necessity. A\ensuremath{\wedge}(1/2+it) phases give alternative products; sequential axioms alone do not select L\"{u}ders transformation.

\par\smallskip \noindent\cite{r94} (Thm4.12,4.16; Thm5.9, Thm5.19 proof). Convex sequential effect spaces admit spectral approximation and homogeneous cone. On B(H), norm-continuous invariant sequential product must be standard. Compare to relative order automorphisms, use bicommutant and unitary conjugacy constraints; inversion-preserving alternative uniqueness follows by inverse symmetry forcing automorphism square identity, root relations remove involution. Not bare sequential axioms and not claimed invariant-only for arbitrary W* factors.

\par\smallskip \noindent\cite{r99} (Thm3.12--13 proof, Prop3.7, Prop4.4). In JB(W), operator commutation of a,b equivalent to generation of associative algebra of mutually operator commuting elements, equivalently squares commute too; if one positive, also Q\_a b\textsuperscript{2}=Q\_b a\textsuperscript{2}. Two-generated Shirshov-Cohn reverses to special case, JBW decomposition handles exceptional factors, positive elements linearly span generated algebra; bidual transports JB case. Sequential product Q\_sqrt(a)b satisfies axioms and is normal in second argument on JBW. Not general Jordan algebra.

\par\smallskip \noindent\cite{r100} (Thm1, proof; Thm2; Thm3 proof). Classifies continuous triple endomorphisms of positive definite 2x2 matrices, completing n\ensuremath{\geq}3 result; logarithm/exponential converts triple identity into linear commutativity-preserving map of Hermitian matrices, restriction to Pauli directions yields alternatives including determinant-scaled conjugation or inverse. Automorphisms require nonzero determinant scaling exponent; continuous sequential endomorphisms of E2 derived by extension and boundary limits. No arbitrary infinite-dimensional classification.

\par\smallskip \noindent\cite{r98} (Theorem 34 and proof, PDF pp. 10 and 12--13 of the author version). Pure diamond-positive endomorphism of EJA equals quadratic representation Q\_sqrt(g(1)). Factor selfadjoint pure map into quadratic map and involutive order automorphism fixing coefficient, squaring cancels automorphism, restrict support for nonfaithful case. Characterizes sequential product via dagger positivity in chosen pure category; EJA finite-dimensional and purity as defined (filter/compression), not arbitrary CP map.

\subsection{Measurement axioms versus reconstruction from projections}
Gleason-type extension is linear reconstruction of a measure, not a classification of binary sequential products. A conditional expectation onto a subalgebra is linear in its single input and may require modular invariance; the quadratic measurement map is linear in the second effect and need not vary continuously in the first. Transition probabilities retain less information than a full family of sequential left maps. The finite phase classification below compares products after fixing both the Jordan order and all sharp left compressions, avoiding an unjustified equivalence between state extension, Jordan reconstruction and operational composition. At rank two the explicit spin-factor phase dependence illustrates the importance of the distinction.

\section{Composition of systems}
The spatial tensor product of von Neumann algebras $M\bar\otimes N$ records commuting factor actions on a Hilbert tensor product. Independent normal product states exist, and with finite-dimensional matrices the composite is again a full matrix algebra. A commuting-operator model instead starts with commuting subalgebras of one common algebra. The two descriptions cannot be assumed equivalent for all correlations. For Jordan systems the universal Jordan tensor product and operational composite axioms must be specified; there is no general reason for a tensor product of arbitrary JBW algebras to have the same properties as a spatial tensor product of complex operator algebras.

Local tomography says that a joint state is determined by local product effects. As a finite-dimensional linear condition, this relates the real dimension of the composite to the product of the local dimensions. Not every Jordan composite is locally tomographic. In particular, the exceptional and real cases illustrate why composition principles can select models even when the underlying single-system theory admits more examples.
\par\smallskip \noindent\cite{r10} (Thm 4.15, Cor 4.16; Thm 4.12). Under specified composite axioms a composite of simple special EJAs is an ideal/direct summand of universal Jordan tensor product. Operator-commuting ranges give homomorphism from universal tensor product onto composite, quotient by ideal splits orthogonally. Exceptional case has distinct obstruction; not general infinite JBW tensor product.

\par\smallskip \noindent\cite{r26} (Lemma 11 and Cor 12). Local tomographic homogeneous self-dual composite under stated symmetry assumptions has (a\ensuremath{\otimes}u)\ensuremath{\circ}(b\ensuremath{\otimes}v)=(a\ensuremath{\circ}b)\ensuremath{\otimes}v and dual identity. Selfadjoint Lie algebra of automorphisms yields multiplication by a\ensuremath{\otimes}u as La\ensuremath{\otimes}1. Combined with Hanche-Olsen and a qubit gives complex Jordan representation; assumptions crucial, no general tensor product of any JBW algebras.

\section{Categorical composition and subfactor extensions}
The tensor category of bimodules describes coupling, relative tensor products and intertwiners. Operator-algebraic nets use local von Neumann algebras indexed by spacetime regions; isotony and locality specify inclusions and commutation, but extensions of nets also carry sector data. A finite-dimensional graph that records overlaps is not a substitute for the full category of bimodules of a general inclusion. The generalisations to infinite index and compact hypergroups make precise additional boundedness and discreteness assumptions that permit reconstruction. These are substantial mathematical tools for modelling distributed quantum systems but are not automatically applicable to a bare OML diagram.
\par\smallskip \noindent\cite{r67} (Def4.1; Prop4.2; Cor4.4; Prop4.5). Generalized Q-systems of intertwiners on properly infinite W* in braided tensor subcategory are closed under braided product; intertwiner braiding identities preserve orthogonal Pimsner-Popa basis conditions, reconstruct semidiscrete inclusion via composed canonical endomorphism and faithful normal expectation. Embeddings of both extensions require distinguished unital labels; infinite Jones index allowed, arbitrary pushout or intersection not established.

\par\smallskip \noindent\cite{r70} (Thm4.51 proof; Thm5.7; Prop4.44). Irreducible local discrete type III inclusion has canonical compact hypergroup acting faithfully by UCP maps with fixed-point algebra equal to smaller factor. Commutative reduced C* algebra duality identifies bimodular UCP maps with probability measures on extreme-point space; transport composition, adjoint and conditional expectation to convolution, involution and Haar measure. Locality/discreteness/irreducibility restrict scope; depth2 yields compact group, not arbitrary quantum group.

\section{Quantum information: entropies, channels and correlations}
Quantum information requires at least an ordered state space, compositional semantics and an explicit operational class of transformations. Relative entropy and divergences quantify distinguishability, and monotonicity under channels is central to the statement of recoverability. In the infinite-dimensional normal category, density matrices cannot uniformly represent states by trace with respect to a finite ambient trace; the formulas must employ a suitable noncommutative integration or modular theory.

For a classical information gain under a channel, one can also ask whether the original quantum states are left undisturbed. This leads to fixed algebras, sufficiency and the relation between states and conditional expectations. Entanglement-breaking maps describe a precise structure of classical mediation, not a synonym for commuting projections. Finally, synchronous probability correlations have a direct formulation in tracial operator presentations. Their finite-dimensional closure, exact finite realisations and commuting-operator variants form distinct sets. A proof about one of these sets cannot be transferred without comparing the representations.
\par\smallskip \noindent\cite{r48} (Thm4.6 proof, Lemmas4.4--4.5). For states with density h\ensuremath{\psi} in L\ensuremath{\alpha}(M,\ensuremath{\phi}), \ensuremath{\alpha}>1, 2-positive trace-preserving map is sufficient for the pair iff sandwiched R\'{e}nyi divergence preserved. Interpolation analytic extremal transfers equality of \ensuremath{\alpha}-norm to p=2 norm of derived state; p=2 recovery criterion and invariant-state characterization transfer sufficiency back. DPI itself needs only positivity, reversal theorem stronger; no general all-positive recovery for \ensuremath{\alpha}>1 claimed.

\par\smallskip \noindent\cite{r50} (Thm4.7 proof, Lemma4.6, Remark4.8). For \ensuremath{\alpha}>1, max\{\ensuremath{\alpha}/2,\ensuremath{\alpha}-1\}\ensuremath{\leq}z\ensuremath{\leq}\ensuremath{\alpha}, \ensuremath{\alpha}<z+1 and finite divergence, equality of channel DPI iff sufficiency for normal positive functional pair. Variational optimizer equality implies equality for derived sandwiched divergence; expected fixed-point algebra preserves derived density, polar decomposition transfers to original density. Boundary \ensuremath{\alpha}=2,z=1 excluded for a reason: equality can fail to imply recovery. Parameters and finite divergence are essential, not all R\'{e}nyi quantities.

\par\smallskip \noindent\cite{r52} (Prop12, Cor14, Prop9 proof). For M\_AB = B(\ensuremath{C^{n}})\ensuremath{\otimes}M\_B with arbitrary W* side information, exponentiated negative conditional min-entropy equals supremal fidelity with specified unnormalized maximally entangled vector under recovery channels. Cone optimization dual associates positive block matrix with diagonal sum 1 to UCP map via Choi correspondence; Radon--Nikodym yields Dmin\ensuremath{\leq}Dmax. This operational identity assumes finite A, does not establish arbitrary local dimension finite realization.

\par\smallskip \noindent\cite{r53} (Thm1; proof generalization, Gaussian modular regularization). For unital two-positive channel and normal states with faithful reference, Araki entropy decrease bounds measured relative entropy to explicitly recovered state using averaged rotated Petz channel. Modular interpolation treats mutually dominated states; Gaussian function of log relative modular operator plus small faithful mixture achieves majorization and entropy upper/lower control, allowing removal of regulator. Nonfaithful reference left as proposed generalization in version. Exact equality recovery and quantitative approximation differ.

\par\smallskip \noindent\cite{r49} (Thm2.10, proof; Thm2.3). For normal unital CP map between properly infinite W* algebras in paper's standing setting, minimal dilation (homomorphism into target, isometry in target) unique up to intertwining unitary in target. Binormal bimodule from state, identify with representation on standard L2 target, map cyclic right-module vector to its dilation vector; commutation with right action places isometry in target, GNS uniqueness yields uniqueness. This is internal dilation not literal preservation of all products by original CP map; finite-index modular Hamiltonian functoriality separately requires finite-dimensional centers.

\par\smallskip \noindent\cite{r65} (ThmA and Thm3.1 proof). For inclusions of II1 factors or finite-dimensional W* algebras, maximum over densities of minimal sandwiched p-Renyi divergence to subalgebra equals negative log Pimsner-Popa lambda for all p in [1/2,infinity]. Order-index domination gives p=infinity upper bound; special projection with expectation scalar in II1 finite-index and finite matrix-block rank/expectation computations give saturation for lower p. General finite algebra p-independence not inferred; distinct Connes-Stormer entropy.

\par\smallskip \noindent\cite{r84} (Thm1, proof; Cor1). Accessible experiments without disturbance are precisely normal CP postprocessings of center of equivalent minimal sufficient experiment, independent of stated tensor/channel variants. Minimal sufficiency forces first marginal identity; multiplicative domain places second marginal in center. Broadcastability iff normally CP-equivalent to classical experiment. Does not mean arbitrary states commute merely from pairwise scalar measurement tests.

\par\smallskip \noindent\cite{r85} (Thm2; Thm4 proof). EB equivalent to measurement-prepare form and arbitrarily many compatible copies, including infinite joint channel; general outcome C* and quantum input Hilbert space. For fixed input W*, EB randomization classes upper/lower Dedekind closed. Compactness subnet of finite joint channels yields symmetric limiting joint channel on norm-dense tensor union, positivity and marginals persist. Distinguish channel randomization vs lattice suprema and normal extensions.

\par\smallskip \noindent\cite{r29} (Thm 2.3, Section 3 and Prop 3.2). Projective/tracial rank comparisons; synchronous trace correlations provide CEP reformulation and finite approximation criterion via matrix moments. Finite spectrum approximations of unitaries connect projection traces to general words. Distinguish graph rank theorem 2.3 from actual Section 3 microstates.

\section{Exact interfaces in quantum-event representation}
Higuchi's Problem 8 comprehensive v0.9 \cite{hig8} contains the relevant theorems in Sections 17--19. Theorem 18.1 (tree path) works with complex C*-vertex algebras, universal amplified GNS representations, and normal injections from edge biduals. The least edge projection dominating an incoming projection is a complete-lattice meet of all possible dominating edge projections; transporting these recursively detects exactly the orders forced in every faithful literal joint model. Lemma 18.2 supplies a model whose extensions to the biduals are faithful and normal. In other faithful representations the normal extensions need not be faithful; nevertheless an interpolating chain remains valid. This precise distinction between universal and represented biduals is central for a W*-survey.

The example in Section 18.3 of the same manuscript shows that a central spectral projection in the edge bidual $C([0,1],M_2)^{**}$ can mediate an order between two private labels although no projection of the edge C*-algebra can mediate it. The two evaluations at endpoints extend normally and take the spectral projection for the point $0$ to the unit and zero, respectively. This is a fixed-model obstruction and not a theorem that the underlying OMP is nonembeddable. Theorem 17.1 fixes two local representations and characterizes faithful weak gluing over a finite-dimensional generated boundary algebra; Corollary 17.2 gives the exact finite ampliation condition and least dimension. These known results suggest that normal-state gluing should be formulated with a specified boundary bimodule and state, not only a poset cover.

Theorem 2.1 of \cite{hig8} gives a standard GNS criterion for each fixed finite OMP: a uniform pair separation gap in all finite moment orders implies a faithful weak Hilbert representation. Theorem 3.1 proves that no fixed moment degree works uniformly over all source OMPs even with a scalar representation and gap $5/24$. Neither theorem imposes a prescribed tracial von Neumann factor or countable joins. The author's countable orthomodular lattice nonembedding paper \cite{hig}, Theorem 1.1 as stated in the cited preprint, gives a distinct obstruction to faithful embeddings into complete or $\sigma$-complete OML hosts; Theorem 4.1 isolates the nonzero element $a$, the identity $\pi_a\pi_X(t)=a$, and the constraints $w(t)\le a^\perp$ on every finite Sasaki word in the prescribed three generators. The obstruction uses only the finite bounded lattice signature on the source. A genuine consequence for W*-lattices requires precisely the stated full embedding signature, not weaker orthosum preservation.

\section{Sequential Jordan phase data: an unpublished structural result}
The following supporting result is given with complete proofs in the accompanying private proof supplement \cite[Thms.~4, 5 and 8; Lems.~6--7]{frt13}, distinct from the established literature \cite{r86,r93,r94,r99}. The supplement is unpublished; public inclusion requires author approval. Let $J$ be a finite-dimensional EJA and $E=[0,1]_J$. Under the convex sequential effect algebra axioms and prescribed sharp quadratic compressions, a positive invertible $a$ (extended from effects by scaling) determines a Jordan automorphism $\alpha_a$ through $L_a=Q_{\sqrt a}\alpha_a$, where $L_a(b)$ denotes sequential action. The automorphism fixes the operator commutant of $a$ pointwise. The phase conditions include $\alpha_1=\mathrm{id}$, scalar homogeneity $\alpha_{ta}=\alpha_a$ for every $t>0$, and $\alpha_{a\circ b}=\alpha_a\alpha_b$ for operator-commuting positive invertibles. For a singular effect with support $p$, $L_a=Q_{\sqrt a}\alpha_{a+1-p}$. The proof uses the invertible normalisation, identification of unital order automorphisms, and singular reconstruction in the support corner; corner consistency and a trace inequality exclude accidental commutation. This is not merely an example of distinct products sharing sharp operations.

The explicit simple-factor classification is:
\begin{center}
\begin{tabular}{p{.42\linewidth}p{.45\linewidth}}\toprule
Simple EJA & Phase parameters\\\midrule
$\mathbb R$, $H_r(\mathbb R)$, $H_r(\mathbb H)$ ($r\ge3$), $H_3(\mathbb O)$ & canonical product only\\
$H_r(\mathbb C)$ ($r\ge3$) & one group character $\mathbb R\to \mathbb T$\\
Rank-two spin factors $\mathbb R\oplus V$ & one group homomorphism $\mathbb R\to O(\ell^\perp)$ per unoriented axis $\ell$, with oriented representatives satisfying $R_{-v}(s)=R_v(-s)$\\\bottomrule
\end{tabular}
\end{center}
Products over simple factors are independent. Continuity of characters is not imposed. Rank-two real and quaternionic matrices belong to the spin-factor case. The spin-vector space has dimension at least two; the same parameterization holds for infinite-dimensional real Hilbert spin factors by the two-point spectral resolution and Hilbert trace inequality. For general JBW algebras, the cited Lemma 6 establishes the singular reconstruction without an extra cutoff-compatibility hypothesis. Put
\[
p_n=1_{[1/n,1]}(a),\qquad a_n=Q_{p_n}a+1-p_n,\qquad X_{a,n}=Q_{\sqrt a\circ p_n}\alpha_{a_n}.
\]
The limit $L_a=\lim_n X_{a,n}$ is in operator norm. Indeed the commuting invertible ratio $a_m\circ a_n^{-1}$ is the unit on the $p_n$ corner, so the commutant-fixing and multiplicativity conditions force $Q_{p_n}X_{a,m}=X_{a,n}$ for $m\ge n$. If $u=\sqrt a\circ p_m$, $v=\sqrt a\circ p_n$, then $\|Q_u-Q_v\|\le 3(\|u\|+\|v\|)\|u-v\|\le6n^{-1/2}$; multiplying by the isometric automorphism gives the claimed norm convergence. The cutoff formula uniquely recovers any prescribed-sharp-action convex sequential product. Each phase and each quadratic map is normal; their operator-norm limit is normal by taking the norm limit of preadjoints. Thus normality in the second argument and corner compatibility are consequences, not open assumptions. By Theorem 8 the additional necessary and sufficient condition on the invertible cocycle is precisely
\[
a\not\mid_J b\ \Longrightarrow\ \lim_n X_{a,n}(b)\ne\lim_n X_{b,n}(a),\qquad a,b\in E,
\]
where $\mid_J$ denotes operator commutation. Whether that test follows automatically from the invertible data on arbitrary diffuse JBW algebras is not established. For necessity, genuine sequential commutation implies spectral-projection commutation by the positivity bounds on continuous functional calculus, normality and spectral cutoff limits (Lemma 7); for sufficiency, the explicit test and the usual quadratic identities verify the SEA commutation axioms. The finite proof therefore does not supply unrestricted diffuse phase classification. Shen--Wu's spectral ansatz and van de Wetering's relative-automorphism and uniqueness results are prior mechanisms, not new discoveries. Unrestricted convex sequential products and the ordinary JB problem are not settled.

\section{Open problems and research directions}
\subsection{Problem 1: state-faithful factorial gluing}
\textbf{Importance: high for classified normal representations; status: positive weak state gluing proved, stronger target candidate.} The pointed GNS construction already gives faithful normal vertex maps and one compatible normal state, not necessarily faithful globally. Reduced amalgamation solves the stronger faithfulness problem when modular-invariance hypotheses hold, without necessarily prescribing the factor type. The gap is simultaneous control of type, state and cross-vertex nonorders. A first proof obligation is to identify a positive density in a common normal faithful representation whose restrictions to the vertex algebras equal the given densities and whose support is the whole ambient algebra. This is a genuine constrained extension problem, not simple alignment of Hilbert modules. For two finite matrices with diagonal shared algebra, express the state restrictions as linear equalities on a positive ambient density and faithfulness as strict positivity. Test whether the intertwining unitary can be chosen while preserving particular strict inequalities. If yes, analyze matrix factorization and then pass to increasing finite-dimensional subalgebra approximations only under hyperfiniteness or an explicitly specified stability hypothesis. A positive result in finite factors would give an exact classified family of prescribed-state weak embeddings; it would not establish general Problem 8 because freely chosen OMP models need not arise from those vertices.

\subsection{Problem 2: exact tracial realization versus ultrapower}
\textbf{Importance: high; status: tree amalgamation with local trace data established, cross moments candidate.} Fixed rational or irrational compatible trace vectors alone are realizable for finite-dimensional tree vertices in $R$. The priority is finite prescribed noncommutative trace moments and exact orthogonality with uniform nonorder gaps. Fix a finite diagram of matrix algebras and inclusions of finite-dimensional edge algebras, a list of cross-vertex *-words and their scalar trace targets. Ask whether a trace vector attained by compatible unital trace-preserving vertex embeddings into $R^\omega$ is attained by such embeddings into $R$ when the underlying finite graph has cycle rank at most a fixed integer. A negative answer requires a specified finite diagram, trace targets and nonorder constraints, with an exact witness in $R^\omega$ but none in $R$. It is insufficient to get a sequence $a_n$ in $R$ with moment constraints tending to their targets, because the attainable moment set for a fixed algebra is not automatically closed. There is substantial prior art on the exact-versus-approximate boundary. Musat--R\o rdam \cite{MRnc}, Proposition 2.4 and Theorem 2.5, produce limiting projection moment data not realized by a finite-dimensional tracial algebra: the specified second-order data force a sum of projections to be a scalar multiple of the unit, and an irrational scalar prohibits finite-dimensional representations. Remark 2.6 proves an exact ultrapower realization; Theorem A.1 in Ozawa's appendix, however, gives exact realization of the corresponding sums of projections in $R$ for every scalar in the interior of the continuous interval; the two extremal points are not covered by that argument. Thus this construction positively illustrates why these known nonclosure examples cannot be used to settle the present $R$ versus $R^\omega$ problem. Dykema--Paulsen--Prakash \cite{DPPnc}, Theorem 4.2, obtain the related nonclosed synchronous-correlation set. Neither finite-dimensional nonclosure nor failure of matrix approximation proves a failure of $R$ realization for already ultrapower-realizable data. The recent Gao--Yu--Zhi preprint \cite{GYZ}, Lemma 4.11, makes the projection-moment approximation versus ultrapower equivalence explicit; its separation of commuting correlations from their matrix-approximable subset is likewise a different question. This research direction therefore restricts to data already attained in the ultrapower, and seeks an exact realization or obstruction in $R$ under the fixed interface conditions. A precise test identifies an exact perturbation modulus: if $\|r_j(a)\|_2\le\varepsilon$ and moment errors are $\varepsilon$ for the finitely presented relations $r_j$, can one change $a$ by $\eta(\varepsilon)$ in $2$-norm to achieve exact relations, with $\eta(\varepsilon)\to0$ uniformly in the ambient matrix size? Even such stability would first give exact relations with approximate prescribed trace values; a separate compactness or interpolation argument is needed for exact trace vector. If exact moment recovery fails, an example with uniformly feasible microstates but no exact $R$ realization is the appropriate negative outcome. It cannot be supplied by invoking the general negative Connes embedding theorem, since the candidate already restricts to microstate-positive data.

\subsection{Problem 3: effective normality constraints}
\textbf{Importance: high for countable event representations.} Define the source to include a countable set of labels, finite orthosum relations and designated joins $p_{n,j}\uparrow p_j$. Do not describe such a partial structure as a W*-algebra without additional linear operations. There is a useful sufficient compactness criterion: take a fixed separable Hilbert space with orthonormal basis $(e_k)$ and finite approximations in which all represented projections $P_a^{(m)}$ are contractions. If for each fixed $a,k$ the set $\{P_a^{(m)}e_k:m\}$ is precompact, one can choose a diagonal subsequence converging strongly on the dense span and hence all vectors. Self-adjointness, idempotence, and every finite polynomial relation pass to the strong limit on uniformly bounded operators. If the tests additionally force
\[
 \|(P_j^{(m)}-P_{n,j}^{(m)})e_k\|\le\epsilon_{j,k}(n)
\]
for all sufficiently large $m$ depending on $(j,k,n)$, where $\epsilon_{j,k}(n)\to0$, then the limiting sequence satisfies the designated join as the strong limit of its increasing projections. Fixed nonorder gap witnesses on specified basis-vector tests pass to the limit. These claims follow by taking limits for each fixed index and then using density; they are sufficient compactness assumptions, not automatically consequences of finite satisfiability. The hard research target is a uniform finite-input condition implying such tightness in a fixed separable carrier. Weak operator compactness by itself is inadequate, since weak limits of projections need not be projections (e.g.\ averaging oscillatory ranges). A computable modulus plus finite-rank bounds for each vector image would deliver a concrete logic-preserving construction. If one instead passes to an unrestricted ultrapower, countable joins can be lost despite all finite relations.

\subsection{Problem 4: Jordan and marked ray reconstruction}
\textbf{Importance: medium-high for invariant classification; status: rank-one mechanism known/easy, higher rank residual.} For a finite marked family of rank-one projections $P_i=|v_i\rangle\langle v_i|$, the Gram matrix $G_{ij}=\langle v_i,v_j\rangle$ determines unitary equivalence of the vector family by the induced isometry of linear spans, provided ambient dimension is equal. Rephasing vectors conjugates $G$ by a diagonal unitary; $|G_{ij}|^2$ is the pair transition probability. If the nonzero-overlap graph is connected, fix a spanning tree and rephase recursively so that every corresponding tree overlap is positive real. Each remaining edge phase is then determined by the product around its fundamental cycle (using fixed edge orientations). Thus pair magnitudes and complex cycle products classify marked rank-one configurations up to unitary equivalence. For a disconnected graph perform the procedure componentwise, and treat component spans as orthogonal. Complex conjugation replaces every phase by its conjugate and provides the antiunitary alternative. This precise finite result is elementary Gram geometry, not new general Jordan classification; it gives the right way to avoid the type $I_2$ reconstruction ambiguity. The residual higher-rank problem replaces scalar phases by block-valued overlap maps, and the gauge groups at vertices become unitary groups. Determine whether a uniform finite collection of cyclic products and spectra classifies marked JBW subalgebra generators in fixed dimension, or construct examples requiring more invariants. A completed classification would be a marked tuple theorem, distinct from global Dye reconstruction.

\subsection{Problem 5: infinite JBW sequential phase classification}
\textbf{Status: finite-dimensional specified-sharp-action case established in a supporting unpublished manuscript; arbitrary diffuse JBW residual. Importance: high for axiomatic measurement theory.}
Cutoff compatibility, singular recovery and second-argument normality are already established in the exact criterion above. The remaining tasks are to classify invertible phase families on diffuse factors and determine whether the nonaccidental-commutation test (5.3) in the accompanying proof supplement is automatic. A counterexample must realize the complete invertible cocycle and its uniquely reconstructed singular action, not merely show a discontinuous character. Finite and infinite Hilbert spin factors are not part of this residual problem.

\subsection{Problem 6: effective tests in restricted normal languages}
\textbf{Status: pure modular quantum logic decidable for specified factors; general continuous universal theory of $R$ not computable; intervening languages require separate analysis. Importance: high for finite certification.}
The unrestricted rational-input exact matrix-realisation claim is false, even with five projections. This is a direct consequence of the sums-of-projections results in \cite{MRnc}, Appendix by Ozawa, Theorem A.1; it is not an additional novelty claim. Write $S=\sum_{i=1}^5P_i$ and impose the rational polynomial relations
\[
 [S,P_i]=0\quad(1\le i\le5),\qquad 2S^2-10S+11I=0.
\]
Each is imposed in a faithful tracial model by the rational equality $\tau(F^*F)=0$ for the corresponding polynomial $F$. The roots $\lambda_\pm=(5\pm\sqrt3)/2$ are strictly inside the continuous interval $((5-\sqrt5)/2,(5+\sqrt5)/2)$ for sums of five projections. By Theorem A.1 there are five projections in $R$ with $S=\lambda_- I$, and all the displayed identities hold. Suppose instead a nonzero finite-dimensional matrix algebra realises them. Every $P_i$ reduces each eigenspace $E$ of $S$. For a nonzero such eigenspace the ordinary matrix trace gives
\[
 \lambda_\pm=\frac{\sum_i\operatorname{rank}(P_i|_E)}{\dim E}\in\mathbb Q,
\]
a contradiction. The argument applies to each nonzero summand of a finite-dimensional tracial algebra. Thus even rational polynomial input and rational zero trace targets do not guarantee exact finite witnesses; no dimension bound for all such $R$-realizable data exists. The countable dyadic test set and decidability theorem for pure lattice equations answer a different question.

The remaining restricted question uses genuinely weaker syntax. Fix finite-dimensional matrix vertex and edge algebras, an acyclic diagram, rational compatible faithful trace vectors and only one specified mixed word per edge, with explicitly fixed local inclusions and rank types. Ask whether these particular finite-interface constraints have a decidable semialgebraic feasibility criterion independent of the ambient finite factor, and an explicit matrix size bound when feasible in $R$. The rational five-projection construction uses a polynomial relation in a sum across all five variables and separate commutation equations; it does not settle this narrower fragment. Local tree existence alone does not determine the specified mixed words. Unrestricted continuous-sentence noncomputability likewise cannot decide this restricted question. A positive result must provide exact finite witnesses; a negative result must give a diagram and allowed constraints with a verified obstruction.

\section{Comparative theorem map}
\begin{center}\small
\begin{tabular}{p{.23\linewidth}p{.32\linewidth}p{.33\linewidth}}\toprule
Data retained & Valid positive statement & Boundary or residual\\\midrule
Projection lattice & Jordan reconstruction with normality and type exclusions & Associative orientation and type I2\\
Normal states & Modular-invariant inclusion yields conditional expectation & Global faithful state and target type\\
Finite-dimensional tree interfaces & Compatible faithful trace vectors realised in $R$ & Mixed moments and exact finite witnesses\\
Metric tracial words & Uniformly bounded approximate equations yield exact ultrapower data & Finite exact realisation, lattice meets and universal computation\\
Finite spectral Jordan effects & Sequential classification with fixed sharp actions & Diffuse cocycles, unrestricted actions\\
Pair ray probabilities & Recover magnitudes; cycle products recover marked rank-one configurations & Higher-rank marked reconstruction\\\bottomrule
\end{tabular}\end{center}
\section{Conclusion}
The separate levels of quantum event structure are OML, ordered Jordan algebra, associative operator algebra, normal state space, and compositional operational category. Rich normal structure does not by itself solve embedding questions. The open problems concern exact realisation, countable order, sequential phases, and typed decidability. The finite-tree and pointed GNS proofs are elementary deductions under explicit hypotheses. The unpublished sequential classification is a separate supporting result. None gives a general resolution of unrestricted orthomodular embedding problems.


\begin{thebibliography}{999}
\bibitem{MRnc} M. Musat and M. R\o rdam, Non-closure of quantum correlation matrices and factorizable channels that require infinite dimensional ancilla, arXiv:1806.10242v4 (2019), \url{https://arxiv.org/pdf/1806.10242v4}.
\bibitem{DPPnc} K. Dykema, V. I. Paulsen and J. Prakash, Non-closure of the set of quantum correlations via graphs, arXiv:1709.05032v3 (2018), \url{https://arxiv.org/pdf/1709.05032v3}.
\bibitem{GYZ} M. Gao, T. Yu and L. Zhi, Separating Quantum Models in the Synchronous Tsirelson Problem, arXiv:2612.09484v1 (2026), \url{https://arxiv.org/pdf/2612.09484v1}.
\bibitem{frt13} J. R. Higuchi, Classifying all sequential products on finite-dimensional Jordan effect intervals, private proof supplement accompanying this survey, version 0.6.2 (25 December 2026), Theorems 4, 5 and 8; Lemmas 6--7. Unpublished; no DOI.
\bibitem{r1} J. Hamhalter, Dye's theorem for tripotents in von Neumann algebras and JBW* triples (2021), \url{https://arxiv.org/pdf/2101.08302}.
\bibitem{r2} J. Hamhalter, Dye's Theorem and Gleason's Theorem for AW*-algebras (2014), \url{https://arxiv.org/pdf/1408.4597}.
\bibitem{r3} Y. Ueda, Some analysis on amalgamated free products of von Neumann algebras in non-tracial setting (2012), \url{https://arxiv.org/pdf/1203.1806v2}.
\bibitem{r4} I. Goldbring \& B. Hart, A computability-theoretic reformulation of the Connes Embedding Problem (2013), \url{https://arxiv.org/pdf/1308.2638}.
\bibitem{r5} C. Herrmann, Test sets for tautologies in modular quantum logic (2020), \url{https://arxiv.org/pdf/2002.12452}.
\bibitem{r6} S. Atkinson \& S. Kunnawalkam Elayavalli, On ultraproduct embeddings and amenability for tracial von Neumann algebras (2019), \url{https://arxiv.org/pdf/1907.03359v3}.
\bibitem{r7} D. Hadwin \& W. Li, A Note on Approximate Liftings (2008), \url{https://arxiv.org/pdf/0804.1387}.
\bibitem{r8} H. Ando \& U. Haagerup, Ultraproducts of von Neumann algebras (2012), \url{https://arxiv.org/pdf/1212.5457v3}.
\bibitem{r9} C. J. Eagle, I. Farah, B. Hart, B. Kadets, V. Kalashnyk \& M. Lupini, Fra\"{i}ss\'{e} limits of C*-algebras (2014), \url{https://arxiv.org/pdf/1411.4066v4}.
\bibitem{r10} H. Barnum, M. A. Graydon \& A. Wilce, Composites and Categories of Euclidean Jordan Algebras (2016), \url{https://arxiv.org/pdf/1606.09331v3}.
\bibitem{r11} A. M. Peralta \& P. Saavedra, Identifying JBW*-algebras through their spheres of positive elements (2025), \url{https://arxiv.org/pdf/2505.03287v2}.
\bibitem{r12} J. Hamhalter, O. F. K. Kalenda, A. M. Peralta, H. Pfitzner, Measures of weak non-compactness in preduals of von Neumann algebras and JBW*-triples (2019), \url{https://arxiv.org/pdf/1901.08056v2}.
\bibitem{r13} J. Hamhalter \& E. Turilova, Structure of associative subalgebras of Jordan operator algebras (2011), \url{https://arxiv.org/pdf/1111.7240}.
\bibitem{r14} Sait\^{o} \& Wright, On Defining AW*-algebras and Rickart C*-algebras (2015), \url{https://arxiv.org/pdf/1501.02434}.
\bibitem{r15} Goldbring \& Hart, The universal theory of the hyperfinite II1 factor is not computable (2020), \url{https://arxiv.org/pdf/2006.05629}.
\bibitem{r16} U. Haagerup, On the uniqueness of injective III1 factor (2016), \url{https://arxiv.org/pdf/1606.03156}.
\bibitem{r17} H. F. de Groote, On a canonical lattice structure on the effect algebra of a von Neumann algebra (2004), \url{https://arxiv.org/pdf/math-ph/0410018}.
\bibitem{r18} U. Haagerup, M. Junge \& Q. Xu, A reduction method for noncommutative Lp-spaces and applications (2008), \url{https://arxiv.org/pdf/0806.3635}.
\bibitem{r19} D. P. Blecher \& L. E. Labuschagne, Von Neumann algebra conditional expectations with applications to generalized representing measures for noncommutative function algebras (2021), \url{https://arxiv.org/pdf/2101.04619}.
\bibitem{r20} C. Houdayer \& Y. Isono, Unique prime factorization and bicentralizer problem for a class of type III factors (2015), \url{https://arxiv.org/pdf/1503.01388}.
\bibitem{r21} N. Ozawa \& S. Popa, Some prime factorization results for type II1 factors (2003), \url{https://arxiv.org/pdf/math/0302240}.
\bibitem{r22} J. Arulseelan, Model Theory of General von Neumann Algebras I: Generalized Ocneanu Ultraproducts (2025), \url{https://arxiv.org/pdf/2508.17241}.
\bibitem{r23} J. Hamhalter, O. F. K. Kalenda \& A. M. Peralta, Determinants in Jordan matrix algebras (2021), \url{https://arxiv.org/pdf/2110.10458v2}.
\bibitem{r24} T. Netzer \& A. Thom, Tracial algebras and an embedding theorem (2010), \url{https://arxiv.org/pdf/1005.0822}.
\bibitem{r25} H. Ando \& I. Goldbring, Model theory and Connes' bicentralizer problem (2026), \url{https://arxiv.org/pdf/2605.12776}.
\bibitem{r26} H. Barnum \& A. Wilce, Local tomography and the Jordan structure of quantum theory (2012), \url{https://arxiv.org/pdf/1202.4513v2}.
\bibitem{r27} A. D\"{o}ring \& C. J. Isham, A Topos Foundation for Theories of Physics: II. Daseinisation and the Liberation of Quantum Theory (2007), \url{https://arxiv.org/pdf/quant-ph/0703062}.
\bibitem{r28} M. Caspers \& P. Fima, Graph products of operator algebras (2014), \url{https://arxiv.org/pdf/1411.2799v2}.
\bibitem{r29} K. Dykema \& V. I. Paulsen, Synchronous correlation matrices and Connes' embedding conjecture (2015), \url{https://arxiv.org/pdf/1503.07207}.
\bibitem{r30} I. Farah, B. Hart \& D. Sherman, Model theory of operator algebras II: Model theory (2010), \url{https://arxiv.org/pdf/1004.0741}.
\bibitem{r31} C. Houdayer, Free Araki-Woods factors and Connes' bicentralizer problem (2009), \url{https://arxiv.org/pdf/0809.3827v2}.
\bibitem{r32} C. Houdayer, A new construction of factors of type III1 (2006), \url{https://arxiv.org/pdf/math/0601188v3}.
\bibitem{r33} K. Kawamura, Classification and realizations of type III factor representations of Cuntz-Krieger algebras associated with quasi-free states (2009), \url{https://arxiv.org/pdf/0806.3119v2}.
\bibitem{r34} I. Ganiev \& F. Mukhamedov, Conditionally expectations and martingales in noncommutative Lp-spaces associated with center-valued traces (2016), \url{https://arxiv.org/pdf/1603.08621}.
\bibitem{r35} G. M. Escolano, A. M. Peralta \& A. R. Villena, The Mackey-Gleason-Bunce-Wright problem for vector-valued measures on projections in a JBW*-algebra (2025), \url{https://arxiv.org/pdf/2509.03213v1}.
\bibitem{r36} J. Hamhalter, O. F. K. Kalenda \& A. M. Peralta, Order type relations on the set of tripotents in a JB*-triple (2021), \url{https://arxiv.org/pdf/2112.03155v2}.
\bibitem{r37} J. Harding \& C. Heunen, Topos quantum theory with short posets (2019), \url{https://arxiv.org/pdf/1903.01897}.
\bibitem{r38} J. Hamhalter, O. F. K. Kalenda \& A. M. Peralta, Finite tripotents and finite JBW*-triples (2020), \url{https://arxiv.org/pdf/1911.08254v3}.
\bibitem{r39} L. J. Bunce \& J. D. Maitland Wright, The Mackey-Gleason Problem, Bull. AMS 26(2) (1992), 288--293, \url{https://arxiv.org/pdf/math/9204228}.
\bibitem{r40} M. Mori, Isometries between projection lattices of von Neumann algebras (2018), \url{https://arxiv.org/pdf/1805.04660v2}.
\bibitem{r41} A. D\"{o}ring \& J. Harding, Abelian subalgebras and the Jordan structure of a von Neumann algebra (2013), \url{https://arxiv.org/pdf/1009.4945v2}.
\bibitem{r42} G. Niestegge, A simple and quantum-mechanically motivated characterization of the formally real Jordan algebras (2020), \url{https://arxiv.org/pdf/1905.04189v2}.
\bibitem{r43} M. Brannan, B. Collins \& R. Vergnioux, The Connes embedding property for quantum group von Neumann algebras (2015), \url{https://arxiv.org/pdf/1412.7788v2}.
\bibitem{r44} P. Jolissaint, Actions of dense subgroups of compact groups and II1-factors with the Haagerup property (2005), \url{https://arxiv.org/pdf/math/0510301}.
\bibitem{r45} I. Chifan, R. de Santiago \& W. Sucpikarnon, Tensor product decompositions of II1 factors arising from extensions of amalgamated free product groups (2017), \url{https://arxiv.org/pdf/1710.05019v2}.
\bibitem{r46} R. Conti \& W. Szyma\'{n}ski, Computing the Jones index of quadratic permutation endomorphisms of O2 (2008), \url{https://arxiv.org/pdf/0805.4655v2}.
\bibitem{r47} M. Bohata, J. Hamhalter \& O. F. K. Kalenda, Decompositions of preduals of JBW and JBW* algebras (2016), \url{https://arxiv.org/pdf/1511.01086v2}.
\bibitem{r48} A. Jen\v{c}ov\'{a}, R\'{e}nyi relative entropies and noncommutative Lp-spaces (2020), \url{https://arxiv.org/pdf/1609.08462v4}.
\bibitem{r49} R. Longo, On Landauer's principle and bound for infinite systems (2018), \url{https://arxiv.org/pdf/1710.00910v2}.
\bibitem{r50} F. Hiai \& A. Jen\v{c}ov\'{a}, \ensuremath{\alpha}-z-R\'{e}nyi divergences in von Neumann algebras: data processing inequality, reversibility, and monotonicity properties in \ensuremath{\alpha},z (2024), \url{https://arxiv.org/pdf/2404.07617v2}.
\bibitem{r51} H. Barnum, C. Ududec \& J. van de Wetering, Self-duality and Jordan structure of quantum theory follow from homogeneity and pure transitivity (2026), \url{https://arxiv.org/pdf/2306.00362v2}.
\bibitem{r52} M. Berta, F. Furrer \& V. B. Scholz, The Smooth Entropy Formalism for von Neumann Algebras (2015), \url{https://arxiv.org/pdf/1107.5460v3}.
\bibitem{r53} S. Hollands, Trace- and improved data processing inequalities for von Neumann algebras (2021), \url{https://arxiv.org/pdf/2102.07479v2}.
\bibitem{r54} A. Wilce, Conjugates, Filters and Quantum Mechanics (2019), \url{https://arxiv.org/pdf/1206.2897v8}.
\bibitem{r55} A. \L{}uczak, On the Commutativity of States in von Neumann Algebras, Results Math. 78 (2023), 132, \url{https://doi.org/10.1007/s00025-023-01903-9}.
\bibitem{r56} M. Bohata, J. Hamhalter \& O. F. K. Kalenda, On Markushevich bases in preduals of von Neumann algebras (2015), \url{https://arxiv.org/pdf/1504.06981v1}.
\bibitem{r57} K. Okamura \& M. Ozawa, Measurement theory in local quantum physics (2015), \url{https://arxiv.org/pdf/1501.00239v3}.
\bibitem{r58} M. Bohata, J. Hamhalter, O. F. K. Kalenda, A. M. Peralta \& H. Pfitzner, Preduals of JBW*-triples are 1-Plichko spaces (2016), \url{https://arxiv.org/pdf/1609.00274v2}.
\bibitem{r59} N. P. Landsman, Poisson spaces with a transition probability (1996), \url{https://arxiv.org/pdf/quant-ph/9603005v2}.
\bibitem{r60} J. Hamhalter \& O. F. K. Kalenda, Measures of weak non-compactness in spaces of nuclear operators (2017), \url{https://arxiv.org/pdf/1711.08906v1}.
\bibitem{r61} K. Morrison \& N. Snyder, Subfactors of index less than 5, part 1: the principal graph odometer, \url{https://arxiv.org/pdf/1007.1730v3} (2026 revision of 2010 preprint).
\bibitem{r62} M. Izumi, K. Morrison, D. Penneys, E. Peters \& N. Snyder, Subfactors of index exactly 5, \url{https://arxiv.org/pdf/1406.2389v2} (2026 revision of 2014 preprint).
\bibitem{r63} N. Afzaly, K. Morrison \& D. Penneys, The classification of subfactors with index at most 5 1/4, \url{https://arxiv.org/pdf/1509.00038v2} (2026 revision of 2015 preprint).
\bibitem{r64} I. Farah, D. Jekel \& J. Pi, Quantum Expanders and Quantifier Reduction for Tracial von Neumann Algebras, \url{https://arxiv.org/pdf/2310.06197v2} (2025).
\bibitem{r65} L. Gao, M. Junge \& N. LaRacuente, Relative entropy for von Neumann subalgebras (2019), \url{https://arxiv.org/pdf/1909.01906v3}.
\bibitem{r66} A. M. Peralta, Surjective isometries between sets of invertible elements in unital Jordan-Banach algebras, \url{https://arxiv.org/pdf/2011.07762v2} (2021).
\bibitem{r67} S. Del Vecchio \& L. Giorgetti, Infinite index extensions of local nets and defects (2017), \url{https://arxiv.org/pdf/1703.03605v1}.
\bibitem{r68} I. Chifan, Y. Kida \& S. Pant, von Neumann algebras arising from surface braid groups, \url{https://arxiv.org/pdf/1412.8025} (2014 preprint).
\bibitem{r69} D. P. Blecher \& M. Neal, Contractive projections and real positive maps on operator algebras, \url{https://arxiv.org/pdf/1905.05836v4} (2019).
\bibitem{r70} M. Bischoff, S. Del Vecchio \& L. Giorgetti, Compact hypergroups from discrete subfactors, \url{https://arxiv.org/pdf/2007.12384v2} (2022).
\bibitem{r71} I. Charlesworth, D. Jekel \& B. Nelson, The complete type decomposition of graph product von Neumann algebras, \url{https://arxiv.org/pdf/2612.39712v1} (23 Dec 2026, new preprint).
\bibitem{r72} F. Arzikulov, Gleason-Type Theorems for AJW-Factors of Type I and Related Jordan Algebras, \url{https://arxiv.org/pdf/2612.01705v1} (Dec 2026 preprint).
\bibitem{r73} Y. Ueda, A Free Product Pair Rigidity Result in von Neumann Algebras, \url{https://arxiv.org/pdf/1610.01842v2} (2018).
\bibitem{r74} C. Houdayer \& Y. Ueda, Rigidity of free product von Neumann algebras, \url{https://arxiv.org/pdf/1507.02157v2} (2017).
\bibitem{r75} C. Houdayer, On some free products of von Neumann algebras which are free Araki-Woods factors, \url{https://arxiv.org/pdf/math/0606271v3} (2008).
\bibitem{r76} I. Chifan \& C. Houdayer, Bass-Serre rigidity results in von Neumann algebras, \url{https://arxiv.org/pdf/0805.1566}.
\bibitem{r77} C. Houdayer \& A. Ioana, Asymptotic freeness in tracial ultraproducts, \url{https://arxiv.org/pdf/2309.15029v1} (2023).
\bibitem{r78} K. Dykema, J. Noles \& D. Zanin, Decomposibility and norm convergence properties in finite von Neumann algebras, \url{https://arxiv.org/pdf/1709.06034v2} (2017).
\bibitem{r79} U. Haagerup \& H. Schultz, Invariant subspaces for operators in a general II1-factor, \url{https://arxiv.org/pdf/math/0611256v1} (2006).
\bibitem{r80} D. J. Foulis, A. Jen\v{c}ov\'{a} \& S. Pulmannov\'{a}, Two projections in a synaptic algebra, \url{https://arxiv.org/pdf/1501.06374v1} (2015).
\bibitem{r81} A. Connes, Une classification des facteurs de type III, Ann. Sci. ENS (4) 6 (1973), 133--252, \url{https://doi.org/10.24033/asens.1247}.
\bibitem{r82} A. M. Gleason, Measures on the Closed Subspaces of a Hilbert Space, J. Math. Mech. 6 (1957), 885--893, \url{https://mathweb.ucsd.edu/~nwallach/gleasonq.pdf}.
\bibitem{r83} F. Combes \& C. Delaroche, Groupe modulaire d'une esp\'{e}rance conditionnelle dans une alg\`{e}bre de von Neumann, Bull. Soc. Math. France 103 (1975), 385ff, \url{https://www.numdam.org/item/BSMF_1975__103__385_0/}.
\bibitem{r84} Y. Kuramochi, Accessible information without disturbing partially known quantum states on a von Neumann algebra, \url{https://arxiv.org/pdf/1710.01599v1} (2017).
\bibitem{r85} Y. Kuramochi, Entanglement-breaking channels with general outcome operator algebras, \url{https://arxiv.org/pdf/1806.05854v2} (2018).
\bibitem{r86} J. Shen \& J. Wu, Sequential product on standard effect algebra E(H), \url{https://arxiv.org/pdf/0905.0596v1} (2009).
\bibitem{r87} H. F. de Groote, Observables, \url{https://arxiv.org/pdf/math-ph/0507019v1} (2005).
\bibitem{r88} N. R. Wallach, An unentangled Gleason's theorem, \url{https://arxiv.org/pdf/quant-ph/0002058v1} (2000).
\bibitem{r89} S. Ayupov \& K. Kudaybergenov, 2-local derivations on von Neumann algebras, \url{https://arxiv.org/pdf/1402.3368v1} (2014).
\bibitem{r90} J. Hamhalter, K. Kudaybergenov, A. M. Peralta \& B. Russo, Boundedness of completely additive measures with application to 2-local triple derivations, \url{https://arxiv.org/pdf/1512.03135v1} (2015).
\bibitem{r91} M. Burgos, F. J. Fern\'{a}ndez-Polo, J. J. Garc\'{e}s \& A. M. Peralta, A Kowalski-S\l{}odkowski theorem for 2-local *-homomorphisms on von Neumann algebras, \url{https://arxiv.org/pdf/1404.7597v1} (2014).
\bibitem{r92} M. Burgos, F. J. Fern\'{a}ndez-Polo, J. J. Garc\'{e}s \& A. M. Peralta, 2-local triple homomorphisms on von Neumann algebras and JBW*-triples, \url{https://arxiv.org/pdf/1405.3836v1} (2014).
\bibitem{r93} J. van de Wetering, Sequential Product Spaces are Jordan Algebras, \url{https://arxiv.org/pdf/1803.11139} (2018).
\bibitem{r94} J. van de Wetering, Three characterisations of the sequential product, \url{https://arxiv.org/pdf/1803.08453} (2018).
\bibitem{r95} M. Mori, Order isomorphisms of operator intervals in von Neumann algebras, \url{https://arxiv.org/pdf/1811.01647} (2018).
\bibitem{r96} C.-W. Leung, C.-K. Ng \& N.-C. Wong, Transition probabilities of normal states determine the Jordan structure of a quantum system, \url{https://arxiv.org/pdf/1510.01487}.
\bibitem{r97} A. D\"{o}ring, Generalised Gelfand Spectra of Nonabelian Unital C*-Algebras, \url{https://arxiv.org/pdf/1212.2613} (2012).
\bibitem{r98} A. Westerbaan, B. Westerbaan \& J. van de Wetering, Pure Maps between Euclidean Jordan Algebras, EPTCS 287 (2019), 345--364, \url{https://doi.org/10.4204/EPTCS.287.19}.
\bibitem{r99} J. van de Wetering, Commutativity in Jordan Operator Algebras, \url{https://arxiv.org/pdf/1912.01903v1} (2019).
\bibitem{r100} L. Moln\'{a}r \& D. Virosztek, Continuous Jordan triple endomorphisms of P2, \url{https://arxiv.org/pdf/1506.06223v1} (2015).
\bibitem{hig} J. R. Higuchi, A Countable Three-Generated Orthomodular Lattice with No $\sigma$-Complete Embedding, arXiv:2610.14859v1 (2026; PDF marked version 3), \url{https://doi.org/10.48550/arXiv.2610.14859}.
\bibitem{hig8} J. R. Higuchi, Weak Hilbert embeddings of orthomodular posets: finite moments, effect extensions and Boolean gluing, version 0.9, \url{https://doi.org/10.5281/zenodo.25603537}.
\bibitem{tak} M. Takesaki, Conditional expectations in von Neumann algebras, J. Functional Analysis 9 (1972), 306--321, \url{https://doi.org/10.1016/0022-1236(72)90004-3}.
\bibitem{dyeorig} H. A. Dye, On the geometry of projections in certain operator algebras, Ann. of Math. 61 (1955), 73--89, \url{https://doi.org/10.2307/1969620}.
\bibitem{herr} C. Herrmann, On the equational theory of projection lattices of finite von Neumann factors, J. Symbolic Logic 75(3) (2010), 1102--1110, \url{https://doi.org/10.2178/jsl/1278682219}, Theorem 5.1.
\bibitem{HW} J. Harding and Z. Wang, Logical aspects of quantum structures, \url{https://arxiv.org/abs/2108.09819}.
\end{thebibliography}
\end{document}